\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{mathtools,amssymb,amsthm}
\usepackage{microtype,booktabs,array}
\usepackage[hmargin=26mm,top=26mm,bottom=23mm,headheight=14pt,headsep=12pt]{geometry}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{HTML}{182E42}
\definecolor{link}{HTML}{135B60}
\definecolor{muted}{HTML}{475663}
\usepackage[unicode,bookmarksnumbered,colorlinks,
  linkcolor=link,citecolor=link,urlcolor=link,
  pdftitle={Gevrey data and finite-time blow-up for the unforced classical Kirchhoff string},
  pdfauthor={Jianuo Xu},
  pdfsubject={Unforced blow-up just below quasi-analytic regularity},
  pdfcreator={},pdfproducer={}]{hyperref}

\ifdefined\pdfinfoomitdate
  \pdftrailerid{}
  \pdfglyphtounicode{summationtext}{2211}
  \pdfglyphtounicode{summationdisplay}{2211}
  \pdfglyphtounicode{producttext}{220F}
  \pdfglyphtounicode{productdisplay}{220F}
  \pdfglyphtounicode{integraltext}{222B}
  \pdfglyphtounicode{integraldisplay}{222B}
  \pdfglyphtounicode{intersectiontext}{22C2}
  \pdfglyphtounicode{intersectiondisplay}{22C2}
  \newcommand{\mapdelimiters}[1]{%
    \pdfglyphtounicode{parenleft#1}{0028}%
    \pdfglyphtounicode{parenright#1}{0029}%
    \pdfglyphtounicode{bracketleft#1}{005B}%
    \pdfglyphtounicode{bracketright#1}{005D}%
    \pdfglyphtounicode{braceleft#1}{007B}%
    \pdfglyphtounicode{braceright#1}{007D}%
    \pdfglyphtounicode{radical#1}{221A}%
  }
  \mapdelimiters{big}\mapdelimiters{Big}
  \mapdelimiters{bigg}\mapdelimiters{Bigg}
\fi
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\R}{\mathbb R}

\newcommand{\Z}{\mathbb Z}

\newcommand{\HH}{\mathcal H}
\newcommand{\ee}{\mathrm e}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\rot}{\mathcal R}
\newcommand{\op}{\operatorname}
\newcommand{\mt}{\mathsf T}
\newcommand{\D}{\mathcal D}
\newcommand{\eps}{\varepsilon}
\newcommand{\wt}{\widetilde}

\newcommand{\osc}{\mathcal A}
\newcommand{\mbar}{\overline c}

\numberwithin{equation}{section}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\Large\bfseries\color{ink} Gevrey data and finite-time blow-up\\[3pt]
for the unforced classical Kirchhoff string\par}
\vspace{11pt}
{\large Jianuo Xu\par}
\vspace{4pt}
{\small\color{muted} December 2026}
\end{center}
\begin{abstract}
For the classical Kirchhoff string on $(0,\pi)$, with homogeneous
Dirichlet conditions and zero force, we construct a finite-time
singularity from one pair of real data belonging to every Gevrey
class of order $s>1$ at every positive radius. More precisely, for
each $p>1$ we construct data of positive, finite spectral radius
for $n/\log^p(\ee+n)$. The data may depend on $p$. The maximal
smooth solution conserves energy and has a smooth weak trace with
strictly smaller energy. For every $\sigma>0$ the logarithm of the
squared energy norm with $2\sigma$ extra derivatives grows as
$(T-t)^{-1/(p-1)}$ up to constant factors. We use Xu's transverse
connections. A variation estimate on long returns permits averaging
of the slow modes and summation of the actual elliptic phases.
Comparing finite problems with a common past gives one choice of
return counts for all truncations. A separate modal estimate gives
necessary growth rates and excludes the endpoint $p=1$.
\end{abstract}
\section{The result and its scope}\label{sec:intro}
A vibrating string whose tension depends on its total elongation
has a common wave speed for all its Fourier modes. In Kirchhoff's
model \cite[Lecture XXIX, \S7]{Kirchhoff}, the changing tension
couples the modes even in the absence of an applied force. We
study the classical law in which the squared wave speed is one
plus the squared $L^2$ norm of the slope. The speed is bounded
above and away from zero by the conserved energy. Can the
string develop a singularity in finite time if its initial Fourier
coefficients decay almost exponentially?

Two results delimit the question. Quasi-analytic data give global
solutions under a divergent integral condition on the weight
\cite{Nishihara,GGqa}. At the other end, the smooth unforced
example of Xu \cite{Xu} has an energy cascade on the integer
spectrum. Its rate of growth turns out to exclude every finite
Gevrey order for its initial data. We construct a faster cascade.
One pair of data belongs to every Gevrey class of order greater
than one, with every positive radius. Within the finer scale
$n/\log^p(\ee+n)$ we locate the exact threshold in $p$ and prescribe
the order at which the radius is positive and finite.

\subsection{The equation and the result}

On $(0,\pi)$ with Lebesgue measure let $A=-\partial_x^2$ with
Dirichlet boundary conditions. The functions
$e_n(x)=\sqrt{2/\pi}\sin(nx)$, $n=1,2,\ldots$, form an orthonormal
basis with $Ae_n=n^2e_n$. Write $q_n=\langle q,e_n\rangle$, and set
\[
 E_n(q,v)=n^2|q_n|^2+|v_n|^2,\qquad
 \HH(q,v)=\|v\|_2^2+\|q_x\|_2^2+\tfrac12\|q_x\|_2^4 .
\]
For a finite-energy state and a nonnegative weight $\phi$ let
\[
 \mathfrak r_\phi(q,v)=
 \sup\big\{r\ge0:\ \sum_{n\ge1}\exp(2r\phi(n))E_n(q,v)<\infty\big\},
 \qquad
 \phi_p(n)=\frac{n}{\log^p(\ee+n)} .
\]
The supremum may be infinite. The argument of the weight is the
frequency $n$, whereas $n^2$ is the eigenvalue. For a trajectory $u$ put
\[
 Z_\sigma(t)=\|A^{1/2+\sigma}u(t)\|_2^2+\|A^\sigma u_t(t)\|_2^2
   =\sum_{n\ge1} n^{4\sigma} E_n(u(t),u_t(t)).
\]

\begin{theorem}\label{thm:main}
For every $p>1$ there are real data $(u_0,u_1)$, a finite time
$T>0$ and a unique maximal smooth solution on $[0,T)$ of
\begin{equation}\label{eq:string}
 u_{tt}+\left(1+\int_0^\pi |u_x(t,x)|^2\,dx\right)Au=0,
 \qquad u(t,0)=u(t,\pi)=0,\qquad (u,u_t)|_{t=0}=(u_0,u_1).
\end{equation}
The solution is jointly smooth up to the spatial boundary and the
initial time. It conserves the doubled energy $\HH$. In
$H^1_0\times L^2$ it has a weak limit $(u_*,v_*)$ with smooth
representatives and no strongly convergent subsequence as $t\uparrow T$.
The construction gives
\[
 \HH(u_0,u_1)=2\,002\,000,\qquad
 \HH(u_0,u_1)-\HH(u_*,v_*)\ge 1\,001\,000 .
\]
For $(q,v)=(u(t),u_t(t))$ at each fixed $0\le t<T$, and for $(q,v)=(u_*,v_*)$,
\begin{equation}\label{eq:radius}
 0<\mathfrak r_{\phi_p}(q,v)<\infty .
\end{equation}
For every $\sigma>0$ one has, with positive comparison constants,
\begin{equation}\label{eq:lograte}
 \log Z_\sigma(t)\asymp (T-t)^{-1/(p-1)}
 \qquad(t\uparrow T).
\end{equation}
\end{theorem}
In particular, one can fix $p=4$ and use \emph{the same} data and
solution for every real $s>1$. Indeed $n^{1/s}=o(\phi_p(n))$,
so for every such $s$ and every $r>0$,
\begin{equation}\label{eq:gev}
 \sum_{n\ge1}\exp(2r n^{1/s}) E_n(u_0,u_1)<\infty .
\end{equation}
The same summability holds at every preterminal time and at the weak
trace. In particular the order may be quantified after the data, the
solution and the terminal time have all been fixed. For $s\ge1$, membership
at some positive radius has the usual spatial meaning with boundary
compatibility. Both components have odd $2\pi$-periodic Gevrey
extensions of order $s$, as proved in Section~\ref{sec:limit}.
No uniform bound on the weighted sums as $t\uparrow T$ is asserted.

\begin{corollary}\label{cor:threshold}
For any state in Theorem~\ref{thm:main}, including the weak trace,
the set of real $q$ for which the $\phi_q$ radius is positive is
$[p,\infty)$. The set for which it is infinite is $(p,\infty)$.
Throughout $[0,T)$ even membership at the critical radius is
independent of time.
\end{corollary}

Indeed $\phi_q/\phi_p\to0$ if $q>p$, and $\phi_p/\phi_q\to0$ if
$q<p$. Thus \eqref{eq:radius} gives both assertions about orders.
The modal comparison in Section~\ref{sec:limit} preserves summability
for every nonnegative frequency weight between two preterminal times.
In particular the data realizing the asserted finite positive radii
for two distinct $p$ must differ.

\subsection{The boundary of global existence}

\paragraph{Local theory.}
Bernstein \cite{Bernstein} proved local existence for the nonlinear
string and global existence under exponential decay of the sine
coefficients. In the modern local theory of Arosio and Panizzi
\cite[Theorem~2.1]{AP}, the natural data space for the strictly
hyperbolic problem is $D(A^{3/4})\times D(A^{1/4})$.
For the law in \eqref{eq:string}, solutions in this class are unique,
conserve energy and retain higher regularity throughout their
lifespan. At a finite maximal time the upper limit of $Z_{1/4}$
is infinite. See also \cite[Theorem~A, in particular (2.3)]{GGalmost}.
Our estimates give an actual limit for $Z_\sigma$ for every
$\sigma>0$, including arbitrarily small $\sigma$. We make no
assertion about continuation in a weaker solution class.

\paragraph{Quasi-analytic weights.}
Nishihara's global theory \cite{Nishihara} includes weights of
order $n/\log n$. Ghisi and Gobbino
\cite[condition (2.1) and Theorem~2.1]{GGqa} obtained a criterion
without a convexity hypothesis. In the present setting, let
$\phi$ be continuous, nonnegative and strictly increasing on
$[0,\infty)$. The two conditions
\[
 \int_1^\infty \frac{\phi(y)}{y^2}\,dy=\infty,\qquad
 \sum_{n\ge1} n\exp(r_0\phi(n))E_n(u_0,u_1)<\infty
 \quad\text{for some }r_0>0
\]
give global existence. Their spectral parameters are the square
roots of the eigenvalues. The factor $n$ comes from their regularity
indices $3/4$ and $1/4$. For the weights considered here
$\log n=o(\phi(n))$, so a reduction of radius absorbs this factor.
The law $m(S)=1+S$ is locally Lipschitz and has infimum one.

For $\phi_p$ the integral has the same convergence behavior at
infinity as $\int^\infty dy/(y\log^p y)$. The weight is eventually
increasing, and we may modify it on a bounded interval when applying
the criterion. Thus $p=1$ already gives global existence, as does
the analytic case $p=0$. In contrast, for $\phi(y)=y^{1/s}$ and
$s>1$ the integral equals $s/(s-1)$. The family in
Theorem~\ref{thm:main} realizes every $p>1$ on the convergent side.
For this family, and for the Gevrey scale, we prove the converse
obstruction directly from the equation in
Corollary~\ref{cor:dichotomy}. These are existence thresholds
within two specified scales. Many nonanalytic weights, including
$\phi_1$, still force global regularity.

\paragraph{Spectral gaps and lifespans.}
There is a different global theory for data with very small tails
at selected cutoffs, going back to Manfrin \cite{Manfrin}.
For example, on the full sine spectrum, the
condition of Ghisi and Gobbino \cite[Definition~2.2 and Theorem~2.4]{GGgap}
for a global energy-conserving weak solution reads
$k^2\exp(k^2)\sum_{n>k}E_n(u_0,u_1)\le1$ for infinitely many $k$.
Spacing the occupied frequencies geometrically does not by itself
imply this estimate. In fact our lower bounds on successive
frequency bands exclude such tails, as explained in
Section~\ref{sec:limit}. Another question concerns how long a
local solution can be guaranteed to exist from a given Gevrey norm.
Matsuyama and Neyt \cite[Theorem~1.1]{MN} give such a lower bound
for the Cauchy problem on Euclidean space. Our necessary estimates
concern the approach to a finite singular time on the string.

\subsection{Energy transfer and the choice of waiting times}

\paragraph{Finite-dimensional motion.}
Each sine coefficient solves the homogeneous equation
\[
 q_n''+n^2 c(t)q_n=0,\qquad
 c(t)=1+\sum_{k\ge1} k^2q_k(t)^2 .
\]
Thus an absent mode stays absent. Finite spectral support is
invariant, and the energy bound makes the corresponding motions
global. An unforced transfer to arbitrarily high frequencies must
amplify modes already present in the initial state.

In a two-mode restriction, Cazenave and Weissler
\cite[Theorem~1.1]{CW} found instability of certain high-energy
simple modes. Ghisi and Gobbino \cite[Theorem~1.1]{GGstable}
proved stability at sufficiently low energy for a fixed pair
of frequencies under hypotheses satisfied by the classical law.
Baldi, Giuliani, Guardia and Haus \cite[Theorem~1.1 and Remark~1.2]{BGGH}
constructed solutions on tori whose norm oscillations can be timed
by an integer sequence over a long finite interval. Their solutions
occupy four Fourier radii. Transfer through infinitely many
different radii in finite time requires separate estimates that
remain uniform as the number of transfers increases.

\paragraph{From a connection to a forced cascade.}
Ghisi and Gobbino \cite[Definition~2.1 and Theorem~2.3]{GGroad}
showed how a two-mode heteroclinic connection leads to blow-up
with an external force on a spectrum containing frequencies
$\lambda^j$, $\lambda>1$. The corresponding eigenvalues are
$\lambda^{2j}$. They truncate the connecting tails and use the
force to join successive passages. The initial data occupy a
single mode. Their force is continuous in time with values in
each spatial Gevrey class of order $s>1$ at every radius. The
separate assertion about time differentiability depends on the
smoothness of the constitutive law. The conclusion in their
equation~(2.7) is an infinite upper limit.

The duration of a passage in \cite[Remarks~2.4--2.5 and \S3]{GGroad}
is particularly relevant here. A time of order $(j+1)^{-2}$ permits
an exponential saving on the scale $\lambda^j/(j+1)^2$ in the force.
In \cite[Theorem~1.1, Corollary~8.1 and Remark~8.2]{GGbill}
the same authors construct a smooth strictly positive law and a
transverse connection, and apply the forced construction. The
operator there is chosen to realize the geometric frequencies.
In the present problem the law and all the available frequencies
are fixed. The exponential estimate has to hold for the initial
tails of a single autonomous solution.

\paragraph{The unforced string.}
The input from Xu \cite[Propositions~2 and~3, \S3]{Xu} consists
of the certified periodic motions, the transverse connections
for a change of one frequency at a time, and the method of
matching finite chains on the integer spectrum. We use version~1 and the corresponding Lean revision
identified in the bibliography. The growth law in \cite[Theorem~1 and the
estimate following it]{Xu} gives
\[
 M(T-h)\asymp h^{-1}\log^2(1/h),\qquad M^2=Z_{1/2}.
\]
By Theorem~\ref{thm:gevrey-necessary} below, positive radius at
any fixed Gevrey order $s>1$ would instead require
$\limsup_{h\downarrow0}h^{s/(s-1)}M(T-h)>0$. Thus the rate
of that solution rules out its use here. An upper bound on its
initial tail alone would leave this point undecided.

\paragraph{Design of the new cascade.}
In generation $j$ the active frequencies have size $Ra^j$,
where $a>1$ and $R$ is a large integer. A return takes time
comparable to $(Ra^j)^{-1}$. Hyperbolicity converts a wait of
$H_j$ returns into exponential smallness on the scale $H_j$.
To obtain the weight $\phi_p$ we choose
\[
 H_j=\left\lceil J^2 a^j\left(\frac{L}{L+j}\right)^p\right\rceil .
\]
For fixed $J,L,R$ this is comparable to $\phi_p(Ra^j)$ at high
frequency. The remaining physical time is comparable to
$(L+j)^{1-p}$, while $\log Z_\sigma$ is comparable to $j$.
These relations explain the rate in \eqref{eq:lograte}. The
principal difficulty is to justify the transfer bounds over
these long waits.

Sections~\ref{sec:geometry}--\ref{sec:matching} keep the energy
surface and reference sections fixed. We first solve a continuous
finite problem for arbitrary admissible integer counts, using
radial bounds on the passive variables and a lower cutoff on
the boundary projections. At these fixed points the active
recurrences are exact. Section~\ref{sec:stationary} uses their
hyperbolicity to bound the total variation of the return states
during each long stay.

Two estimates depend on this variation bound. For a much slower
passive mode, the arithmetic mean of the actual stiffness on
one return gives a comparison with error quadratic in the
frequency ratio. The variation of these means controls the
cost of changing the energy norm between returns. For comparable
frequencies the varying spectral bases allow us to add the
actual elliptic angles and multiply the actual hyperbolic
expansion factors. Sections~\ref{sec:far} and~\ref{sec:bands}
give estimates for partial passages in both time directions.

Finally, an integer count selected from a trial trajectory could
depend discontinuously on that trajectory. Section~\ref{sec:causal}
compares arbitrary finite solutions with the same earlier counts.
The comparison yields a chronological choice valid for every
later truncation and every fixed point. All auxiliary bounds then
become inactive. Section~\ref{sec:limit} passes to one infinite
wave, including the terminal profile. Section~\ref{sec:gevrey-necessary}
derives independent necessary growth estimates. Section~\ref{sec:formal}
gives a second construction with a power rate at Gevrey order
three and identifies the statements verified in Lean.

\section{The finite chain and the clock}\label{sec:geometry}
Use variables $x_i=\omega_i w_i$, $v_i=\dot w_i$ and $Z_i=(x_i,v_i)$
for a finite set of positive frequencies. Write $M_b(s)=bs+s^2/2$.
In a time unit with scaled frequencies $\rho_i$, the equations and
energy surface are
\begin{equation}\label{eq:modal}
 x_i'=\rho_i v_i,\qquad v_i'=-\rho_i c x_i,\qquad
 c=\beta+\sum_i x_i^2,\qquad
 \sum_i v_i^2+M_\beta\Big(\sum_i x_i^2\Big)=E .
\end{equation}
The prime refers to scaled time. Take $f=1$, $g=18/5$,
$\beta=1/2000$ and $E=1001/2000$. Constant rescaling to
\eqref{eq:string} will be made after passage to the limit.

\subsection{Sections, cuts and parameters}
Use \cite[Proposition 3]{Xu} for one sufficiently small $\nu_0>0$
with $a=1+\nu_0^2<g/f$. The four edges have successive periodic ends
\[
 L_f(f,g),\quad Q_f(af,g),\quad L_g(af,g),\quad
 Q_g(af,ag),\quad L_f(af,ag) .
\]
The first and third edges replace one label each and are called
switches. Their active subsystem consists of the union of the end
supports, hence three modes. The other two edges are planar, with
two active modes. At both ends of each edge the periodic orbit is
hyperbolic on the fixed-energy section in that active subsystem.
The connections are transverse there. Each supported oscillator
is nontrivial. The last orbit agrees with the first after frequency
dilation, signs and a choice of phase.

Use labels $i=(l,d)$ with $l\ge0$ and $d=F,G$, also written $F_l,G_l$.
Their ideal frequencies are
\[
 \Omega_{l,F}=a^l f b_{l,F},\qquad \Omega_{l,G}=a^l g b_{l,G}.
\]
The factors $b_{l,d}$ range in a small common closed interval about
one. Number the marks by $m\ge0$ and write $j(m)=\lfloor m/4\rfloor$.
Edge $m$ goes from mark $m$ to mark $m+1$. In generation $j$ the first
switch introduces $F_{j+1}$ and removes $F_j$, with $G_j$ present.
The second introduces $G_{j+1}$ and removes $G_j$, with $F_{j+1}$
present. Use $\Omega_i/a^j$ on edges of generation $j$. At a
new generation the left and right time units differ by $a$.
Multiplying all frequencies by the same number divides the period
by that number and preserves the section map in $(x,v)$ coordinates.

Mark $x_F=0,\ v_F>0$ on the supported orbit, using the active $F$
oscillator at that end. Such crossings follow by oscillation of a
nontrivial solution with a positive lower bound on the coefficient.
Choose the lifts and the common full returns as in
\cite[Section 3.1]{Xu}. An introduced pair can be reflected on the
introduction edge and thereafter, since it vanishes at the source
orbit. This permits the positive $F$ crossing at the generation
seam. The remaining $G$ reflection commutes with the flow and
conjugates the internal derivative by $\pm I$. Fix the lifts
successively on the infinite chain. At the section the marked $F$
pair is omitted, with velocity reconstructed by the positive
square root in the energy. The supported $G$ pair is internal.
On a switch the other stored active pair is external, the new pair
at the source and the old pair at the target. Planar edges have no
external coordinate.

The parameter box now used concerns only frequencies. Keep
$(\beta,E)$ fixed, including during the finite matching.
The marked pair continues in the two frequencies by hyperbolicity.
On an intermediate section a cut of a transverse connection
persists by the implicit function theorem, applied to the stable
and unstable manifolds. Fix the common marked orbit, phase and period
as functions of its two supporting frequencies. Choose the connection
and cuts using only the active frequencies of that edge. Make these
choices for all the finitely many sign lifts before excluding passive
frequencies. We use smooth dependence of the local
invariant manifolds of a hyperbolic fixed point and of its inverse.
Near the two ends choose cuts on the respective end sections,
separated by one central flight. On the tails use returns near a
full period of the associated marked orbit. An intermediate crossing
is allowed. A return always refers to the crossing in a specified
window. Taking the frequency box small and compact gives uniform
positive lower and upper duration bounds, and a positive lower bound
for the velocity at every selected crossing. Indeed these bounds
hold on the compact family of marked orbits and on every fixed
finite portion of an edge. On the tails they follow by convergence
to the marked orbits. Transversality of the crossing yields uniform
bounds for derivatives of the stopped maps in a neighborhood of
each of the sections. At a common mark the two incident sections
have the same internal derivative, since the supported return maps
are identical after changing time units.

Denote the reference stored active vector at an edge node $s$ by
$a_s^0$ and the internal marked pair at the corresponding end by
$M_m^0$. The depth $d_s$ is the number of returns between $s$ and
its cut on that side, zero on either cut. Depth decreases along an
outgoing half and increases along an incoming half. For some
$\mu>0$, uniformly on this frequency box,
\begin{equation}\label{eq:profile}
 |a_s^0-(M_m^0,0)|\le C\ee^{-\mu d_s},
\end{equation}
omitting the external entry on planar edges. This follows by
contraction on local stable manifolds in forward time and on local
unstable manifolds in reverse time. In a suitable norm each
contraction constant can be taken uniformly less than one after
restriction to a neighborhood of the nominal system. The finitely
many remaining steps only affect $C$. The difference between the
return duration and the limiting period has the same bound.

At a mark on a switch the derivative splits into the internal
derivative and the external oscillator transfer. Both cross terms
vanish because the external pair is zero on the periodic orbit
and its contribution to the stiffness and the energy is quadratic.
Each block has determinant one, by Hamiltonian section invariance
for the supporting pair and the oscillator equation for the other.
Each has one stable and one unstable line, uniformly separated.
Decrease $\mu$ if needed so that all stable multipliers in these
sections have modulus at most $\ee^{-\mu}$ and all unstable ones
have modulus at least $\ee^\mu$.

\subsection{Durations and small parameters}
Fix $p>1$. Choose $L>0$ so large that $b_*=a(L/(L+1))^p>1$. Set
\begin{equation}\label{eq:clock}
 w_j=\left(\frac{L}{L+j}\right)^p,\qquad
 H_j=\left\lceil J^2 a^j w_j\right\rceil,\qquad
 \delta_j=\eps a^{-j},\qquad R_l=e^{-r_* H_l}.
\end{equation}
Here $J\ge1$ is an integer. Use the constants
\[
 \eps=\ee^{-J},\qquad \alpha=\mu/8,\qquad
 A_*=2a,\qquad r_*=\alpha/(8a),\qquad \xi=r_*/4.
\]
The width of the active trial set will be $\eps$ for all generations.
The smaller quantity $\delta_j$ measures the variation that can be
allowed on one return in generation $j$. We have
\begin{equation}\label{eq:clockest}
\begin{gathered}
 J^2 b_*^j\le J^2 a^j w_j\le H_j\le 2J^2 a^j w_j,\qquad
 H_j\le H_{j+1}\le A_*H_j,\\
 \sum_j H_j a^{-j}\le C J^2,\qquad \sup_j H_j\delta_j=o(1).
\end{gathered}
\end{equation}
The ratio of consecutive unrounded quantities is at least $b_*$.
In particular $b_*^l\ge1+(b_*-1)l$ gives, for fixed $c>0$, $q\ge0$
and integer $k_0\ge0$,
\begin{equation}\label{eq:tail}
 \sum_{l\ge0}a^{ql}e^{-c H_l}=O(e^{-cJ^2}),\qquad
 \sum_{l\ge\max(0,j-k_0)}a^{ql}e^{-cH_l}=o(\delta_j).
\end{equation}
For the second estimate use $a^j\le a^{k_0+l}$ in that range.
Polynomial factors in $H_l$ can be absorbed by decreasing $c$.
All small $o$ estimates are uniform as $J\to\infty$ over the finite
length, nodes, labels and allowed waits. Constants with subscript
$K$ may also depend on the specific periodic factors selected below.

Choose the band width $K\ge1$ by the far estimates in
Section~\ref{sec:far}, using only the compact box, the fixed
clock constants and the margins above. Then select frequency
factors, and only afterwards take $J$ large and the integer scale
$R\ge \ee^{4J}$. Throughout use
\[
 H_{j(m)}\le n_m\le H_{j(m)}+M_K,\qquad M_K=2(2K+1),
\]
with integer $n_m$. The middle $C_m$ has $n_m$ returns to the
following cut and $n_m$ from the preceding cut, omitting the missing
halves at either global end. Thus each edge consists of an outgoing
half, one flight and an incoming half. The finite problem uses the
first $4N$ edges and all labels $0\le l\le N$. As $J^2\ge M_K$,
each generation has between $H_j$ and $C H_j$ steps with $C$
independent of $K$. At a switch endpoint for a label $l$ we have
$n_m\ge H_l/A_*$. In particular
\begin{equation}\label{eq:reserve}
 e^{-\alpha n_m/2}\le e^{-\alpha H_l/(2A_*)},\qquad
 e^{-(\mu-\alpha)n_m}=o(\delta_j)
\end{equation}
on either incident edge of generation $j$.

\subsection{Passive intervals and generic factors}\label{sec:generic}
On an edge all labels outside its active union are passive. A label
has at most two passive intervals, one before introduction and one
after removal. In each take the band of edges with $|j-l|\le K$.
Orient it from the outer end toward the switch. With
$m_-=4\max(0,l-K)$ and $m_+=4\min(N,l+K+1)$ the chronological
edge lists, excluding the right endpoint, are
\[
\begin{array}{ccc}
\toprule
 &\text{past band }(l>0)&\text{future band }(l<N)\\
\midrule
 F_l &[m_-,4l-4)&[4l+1,m_+)\\
 G_l &[m_-,4l-2)&[4l+3,m_+)\\
\bottomrule
\end{array}
\]
The future band is traversed backwards. Each nonempty band ends
in a hyperbolic half in its direction of travel, by the external
block of the switch. Denote the unit expanding line vector in
that direction by $e$ for the ideal frequencies. Use the same switch convention
for an empty band, in particular the forward unstable line at the source for $F_1$. Outside the band call the interval far.

We recall why the exclusions of \cite[Section 3.2]{Xu} can be made
before any timing choices. Increase $K$ so frequencies more than
$K$ generations apart differ by a factor greater than two throughout
the box. Choose the factors periodically in $l$ with period
$P_b>2K+6$, independently for the two letters and all residues.
A passive label in a band has its own free factor when the active
frequencies of one edge there are fixed. Indeed the active
generations are $j,j+1$ and an equal residue with the same letter
would be the same label. Coincidences of distinct comparable labels
involve finitely many types modulo $P_b$ and are excluded. This gives
uniform relative separation for the chosen array.

A passive oscillator satisfies
$Z'=\rho\osc(c) Z$, where
$\osc(c)=\left(\begin{smallmatrix}0&1\\-c&0\end{smallmatrix}\right)$.
The transfer has determinant one. At a nominal period of length
$\tau$ its trace is analytic in $\rho$ and equals
$2-\rho^2\tau\int_0^\tau c(t)\,dt+O(\rho^4)$ by iteration of the
integral equation. Exclude every trace $2\cos(\pi u)$ for
$u\in\mathbb Q$. Each level has a discrete exceptional set.
If both ends of a passive edge are hyperbolic, exclude a nonzero
solution decaying at both ends of the entire connection. For distinct
positive frequencies such decaying solutions of $-x''=\rho^2 c x$
are orthogonal in $L^2(\R,c\,dt)$ by integration by parts. They and
their derivatives decay exponentially by the tail dichotomy
in Section~\ref{sec:bands}. Separability gives at most countably many
exceptional frequencies. The condition is measurable. Take a unit
vector at a cut, require its transports to the $h$-th returns towards
both ends to be bounded by $m e^{-h/m}$ for all $h\ge0$, then project
out the compact unit circle and take the union over integers $m\ge1$.
Each projected set is relatively closed by finite-time continuity.
Intersect with the open conditions on the limiting blocks.
Fubini removes a null set of factor choices. This works for both
sign lifts. Fix the factors once. Up to time units and reflections,
all nominal edge and band types now form a finite list.

Round $\omega_i=\lfloor R\Omega_i+1/2\rfloor$.
For $J$ large the integers are distinct and positive by separation
and the uniform lower bound on $\Omega_i$. On generation $j$ use
time $\tau=Ra^j t$ and
\begin{equation}\label{eq:round}
 \rho_i=\omega_i/(Ra^j)\asymp a^{l-j},\qquad
 |\rho_i-a^{-j}\Omega_i|\le (2Ra^j)^{-1}=o(\delta_j).
\end{equation}
The constants in comparability can be fixed on the original box.
One may take $R=\lceil\ee^{4J}\rceil$. Only the finitely many
comparisons at comparable frequencies per period are needed for
relative separation. Thus the lower bound on $J$ for this rounding
is independent of the cutoff.

\section{Trial tables and short arcs}\label{sec:local}

Throughout the construction the constants of \eqref{eq:modal} are
$\beta,E$. In the notation of \cite[Section 3]{Xu} both offsets
$B,G$ vanish. We use the same active width $\eps$ in every
generation. The smaller scale $\delta_j$ will control changes
between successive returns in the middle of a long stay.

\subsection{A convex set of tables}

Fix $N\ge1$ and any allowed counts. At each section node $s$ store
the pairs $z_{i,s}=(x_{i,s},v_{i,s})$ through generation $N$,
omitting the marked $F$ pair. At a shared middle identify the
entries of the two incident edges by physical label, including
any entry external on one side and passive on the other.
Apply the constraints of each incident edge in its own chart.
In step formulas $s,s+1$ always belong to the same edge.
Write $z_{s,\rm act}$ for the stored active coordinates. Use
Euclidean length on a pair and set
\[
 |h|_{s,\lambda}=\max\big\{|h_{\rm int}|,
                      \ee^{\lambda d_s}|h_{\rm ext}|\big\}
\]
on these coordinates, omitting the external term on a planar edge.
Use $|h|$ for the unweighted norm.

For every edge of generation $j$ impose, with $i=(l,d)$,
\begin{equation}\label{eq:trialbox}
 \begin{aligned}
 |z_{s,\rm act}-a_s^0|_{s,\alpha}&\le\eps,\\
 |z_{i,s}|&\le R_l
     &&\text{on passive entries and external endpoints},\\
 |z_{i,s+1}-z_{i,s}|&\le C_{\rm slow}\rho_i R_l
     &&\text{on every step for $l<j$}.
 \end{aligned}
\end{equation}
All labels in the last line are passive on the entire edge.
To choose $C_{\rm slow}$, take $D_0$ strictly above the uniform
bound on nominal durations, $C_0$ above the bound on $\|\osc(c)\|$
from energy $E$, and $c_1$ above the bound on $\rho_i$ for $l<j$
in \eqref{eq:round}. Take
$C_{\rm slow}>D_0 C_0\exp(D_0 C_0 c_1)$.
These constants can be fixed on the original compact box.
In particular if a step of duration at most $D_0$ propagates
a pair of initial length at most $R_l$ by the oscillator equation
in such a coefficient, integration gives the last inequality for
$l<j$.

These constraints give a compact convex set by the closed norm
bounds on affine functions, linear identifications and bounds on
all coordinates. To see nonemptiness, use the nominal active
profiles at interior nodes. At each middle $C_m$, including both
global ends, use the marked internal value $M_m^0$. Set all
external endpoints and passive entries to zero. By \eqref{eq:profile}
the weighted cost at either copy of a middle is at most
$C\ee^{-(\mu-\alpha)n_m}=o(\eps)$ by \eqref{eq:reserve}.
The slow increments vanish. On any trial the external pair at any
depth has length at most $C\ee^{-\alpha d_s}$.

\subsection{True arcs on the whole trial set}

For fixed $q\ge0$ write $\Sigma_q=\sum_{l\ge0}a^{ql}R_l^2$.
By \eqref{eq:tail}, $\Sigma_q=o(\eps^b)$ for each fixed $b>0$.
At each node, restore the omitted pair with label $f_s$ by
\[
 x_{f_s}=0,\qquad
 v_{f_s}=\left(E-\sum_{i\ne f_s}v_{i,s}^2
             -M_\beta\Big(\sum_{i\ne f_s}x_{i,s}^2\Big)\right)^{1/2}.
\]
The nominal root has a uniform positive margin. The active
deviation changes the radicand by $O(\eps)$, and the passive
contribution changes it by $O(\Sigma_0)$ since there are at most
two labels per generation. Thus the root stays uniformly positive.

Start the full finite flow independently at each step source.
In generation time the energy identity in \eqref{eq:modal} follows
by differentiation. It bounds the total squared length of all pairs
and gives $\beta\le c\le C$, so the flow exists throughout $[0,D_0]$.
For the passive labels $\mathcal P$ of this edge put
\[
 W=\sum_{i\in\mathcal P}(1+\rho_i^2)(c x_i^2+v_i^2).
\]
At the start $W\le C(\Sigma_0+\Sigma_2)$ by \eqref{eq:round}.
While $W\le1$ the identities
\[
 c'=2\sum_i\rho_i x_i v_i,\qquad
 c''=2\sum_i\rho_i^2(v_i^2-cx_i^2)
\]
give uniform bounds on both derivatives. Indeed the active
frequencies in this time unit are bounded, and the passive parts
are bounded by $C W$. Since $(c x_i^2+v_i^2)'=c'x_i^2$, we have
$|W'|\le C W$ while $W\le1$. For large $J$, Gronwall's inequality
excludes a first hit of one on $[0,D_0]$.
The same single-pair identity bounds the propagators in this
coefficient in both directions on every subinterval, uniformly
in the tested frequency. Thus each passive pair $Z_i=(x_i,v_i)$
on the arc satisfies
\[
 \sup_{[0,D_0]}|Z_i|\le C R_l,\qquad
 \sup_{[0,D_0]}|Z_i-Z_i(0)|\le C\rho_i R_l .
\]
The second estimate follows by integration. All these bounds
use only the original compact box and the fixed clock constants.

Write $u=z_{s,\rm act}$ and let $F_s(u)$ be the ideal active step
at frequencies $\rho_i^0=a^{-j}\Omega_i$, with its own positive
energy lift, prescribed crossing and projection onto the receiving
stored coordinates. Thus $F_s(a_s^0)=a_{s+1}^0$. Use hats for this
ideal motion from $u$ and superscript $0$ for the nominal motion
from $a_s^0$. Write $\mathcal Z(t)$ for the vector of all active pairs along
an arc, including the restored pair, and $c_s$ for its actual
coefficient from all modes. On $[0,D_0]$ we have
\[
 \|\mathcal Z-\widehat{\mathcal Z}\|_{C^1}+\|c_s-\widehat c_s\|_\infty
 \le C(\Sigma_0+R^{-1}a^{-j})=O(\eps^2).
\]
In fact the initial lift error is $O(\Sigma_0)$, the passive
squared positions have sum $O(\Sigma_0)$ throughout, and
\eqref{eq:round} controls the error of the active frequencies.
Gronwall's inequality for the bounded active system gives the
state estimate, and the equations give the derivative estimate.
Here $R\ge\ee^{4J}$. Smooth dependence on the active input gives
an additional $O(\eps)$ in comparing with the nominal motion.

At the nominal stop the derivative of the receiving marked
position is bounded below by a positive constant, by the velocity
margin and the lower bound on the active frequency. The uniform
bounds on the active accelerations preserve a positive lower
bound in a common small window about each nominal stop, contained
in $(0,D_0)$. The preceding comparisons preserve this bound up to
a fixed factor and the opposite signs at the two ends of the
window. Hence the actual crossing there exists uniquely, with
positive velocity. Its time $\tau_s$ satisfies
\[
 |\tau_s-\widehat\tau_s|\le C\eps^2,\qquad
 |\tau_s-\tau_s^0|\le C\eps .
\]
All stops stay in a fixed compact subinterval of $(0,D_0)$.
The times and stopped outputs are continuous on the trial set by
continuous dependence and transversality. Use $Y_s$ for the
projection of $\mathcal Z(\tau_s)$ onto the receiving stored active pairs,
so $\widehat Y_s=F_s(u)$.

Define the mean $\mbar_s=\tau_s^{-1}\int_0^{\tau_s}c_s(t)\,dt$
and the transfer $T_{i,s}=\Psi_{i,s}(\tau_s)$ by
\[
 \Psi_{i,s}(0)=\Id,\qquad \Psi_{i,s}'=\rho_i\osc(c_s)\Psi_{i,s}.
\]
These are continuous in the trial. Each transfer has determinant one
because its generator has trace zero. Use $T_{i,s}^0$ for the
corresponding nominal transfer at the ideal frequency and $\mbar_s^0$
for the nominal mean. Uniformly on all trials,
\begin{equation}\label{eq:returncompare}
 |\mbar_s-\mbar_s^0|\le C\eps,\qquad
 \|T_{i,s}-T_{i,s}^0\|\le C_K\eps
 \quad\text{for $i$ passive in a band}.
\end{equation}
The first bound holds on every step by the lower duration bound.
For the second, variation of constants at equal times costs at most
$C(|\rho_i-\rho_i^0|+\rho_i^0\|c_s-c_s^0\|_\infty)$ using the
uniform propagator bounds. Changing the stop costs at most
$C\rho_i|\tau_s-\tau_s^0|$. The frequencies in a band are bounded
in terms of $K$. The same argument for an active oscillator compared
to the ideal motion from $u$ gives a matrix error $O(\eps^2)$.

\subsection{The active residual and joins}

Put $A_s=DF_s(a_s^0)$. On the entire trial set we claim
\begin{equation}\label{eq:localresidual}
 r_s=Y_s-a_{s+1}^0-A_s(z_{s,\rm act}-a_s^0),\qquad
 |r_s|_{s+1,\alpha}\le C\eps^2 .
\end{equation}
The comparison with the ideal motion from $u$ gives
$|Y_s-F_s(u)|\le C\eps^2$. Uniform second derivative bounds give
the unweighted Taylor estimate. On a switch return the external
pair is retained. Its matrix comparison error multiplies its
initial length $O(\ee^{-\alpha d_s})$. For the Taylor estimate
write the ideal external output as $T(u)u_{\rm ext}$, with $T$
the stopped oscillator matrix, a smooth function of the active
input with uniformly bounded derivatives through order two.
For $a_0=a_s^0$ and $h=u-a_0$ its remainder is
\[
 [T(u)-T(a_0)-DT(a_0)h](a_0)_{\rm ext}
       +[T(u)-T(a_0)]h_{\rm ext}.
\]
Its length is at most $C\eps^2\ee^{-\alpha d_s}$ by
\eqref{eq:profile} and \eqref{eq:trialbox}. The depths change
by one on a return and both vanish on a central flight, proving
\eqref{eq:localresidual}.

For a join inside one edge suppose the stored active equation
$Y_s=z_{s+1,\rm act}$ holds. Then all active positions agree there,
including the omitted one since its position is zero. Let $[c]$
be the next starting coefficient minus the preceding final one.
For $l<j$ the difference of the passive pairs at the join is at
most $C\rho_i R_l$ by integration on the arc and the last line of
\eqref{eq:trialbox}. For $l\ge j$ use $C R_l$. Taking differences
of squares gives
\begin{equation}\label{eq:localjump}
 |[c]|\le C a^{-j}\Sigma_1+C\sum_{l\ge j}R_l^2=o(\delta_j).
\end{equation}
Here we used \eqref{eq:tail} and $\Sigma_1=o(\eps)$.
Thus when the stored active equations hold, the sum over such
joins in generation $j$ is $O(H_j\delta_j)=o(1)$. This estimate
requires no passive recurrence.

\subsection{Differences of stopped arcs}

\begin{lemma}\label{lem:difference}
Compare two trial steps on the same edge with the same $J,R$ and
frequency array. The cutoffs and counts may differ. Use either
the same nominal step or two returns on the same half with both
source depths at least $D$, for $D$ sufficiently large.
Extend missing passive pairs by zero. Write $\Delta$ for first
minus second and set
\[
 b=|\Delta z_{s,\rm act}|,\qquad
 B=\sum_{i=(l,d)\in\mathcal P}R_l|\Delta Z_i(0)|.
\]
Here each difference uses the source index of the respective step.
Uniformly in the trials,
\begin{equation}\label{eq:localdifference}
 \begin{aligned}
 \|\Delta c_s\|_{\infty,[0,D_0]}+|\Delta\tau_s|
                   +|\Delta\mbar_s|&\le C(b+B),\\
 \|\Delta(T_{i,s}^{\pm1})\|&\le C\rho_i(b+B),\\
 |\Delta Y_s-A\Delta z_{s,\rm act}|&\le \theta b+C B .
 \end{aligned}
\end{equation}
The transfer bound holds at any common tested frequency $\rho_i>0$.
For the same nominal step use $A=A_s$ and $\theta=C\eps$.
For deep returns use the limiting marked derivative of this half
or the nominal derivative at any source depth at least $D$ on it,
with $\theta=C(\eps+\ee^{-\mu D})$. All active norms here are
unweighted. The constants can be taken uniform on the original
compact box.
\end{lemma}

\begin{proof}
Write $X(t)$ for the sum of the passive squared positions and $V$
for the sum of the passive squared initial velocities. The zero
extensions solve the same oscillator equations as the other passive
pairs in their respective coefficients. Variation of constants and
the uniform propagator bounds give
\[
 |\Delta Z_i(t)|\le C|\Delta Z_i(0)|
                    +C\rho_i R_l\|\Delta c_s\|_\infty .
\]
Consequently
\[
 |\Delta X(0)|+|\Delta V|\le C B,\qquad
 \|\Delta X\|_\infty\le C B+C\Sigma_1\|\Delta c_s\|_\infty .
\]
Write the active lift and evolution as
\[
 \mathcal Z(0)=\mathcal L(u,X(0),V),\qquad
 \mathcal Z'=\mathcal F(\mathcal Z,X,\rho_{\rm act}).
\]
The ideal versions use $X=V=0$ and $\rho_{\rm act}^0$.
These maps have bounded derivatives through order two on the
relevant neighborhoods by the positive lift margin and bounded
active rates. For deep returns both inputs are within
$C(\eps+\ee^{-\mu D})$ of the same marked input by
\eqref{eq:profile}. Thus in either case the inputs lie in a common
smooth chart and the joining segment stays in its domain.

The lift and Gronwall's inequality give
$\|\Delta \mathcal Z\|_\infty\le C(b+B+\|\Delta X\|_\infty)$.
Subtract $c_s=\beta+X+\sum_{\rm act}x_i^2$ and absorb the term with
$\Sigma_1=o(1)$. We obtain
\[
 \|\Delta c_s\|_\infty+\|\Delta \mathcal Z\|_\infty\le C(b+B),\qquad
 \|\Delta X\|_\infty\le C B+C\eps^2 b .
\]
To compare with the difference of the two ideal motions from
their respective inputs, put $Q=\Delta \mathcal Z-\Delta\widehat{\mathcal Z}$.
Then
\[
 |Q(0)|\le C(B+\eps^2 b),\qquad
 |Q'|\le C|Q|+C(B+\eps^2 b).
\]
Indeed in subtracting the lifts, the terms involving the passive
increments cost $C B$. The averages of the input derivatives
along the actual and ideal segments differ by $O(\Sigma_0)$.
For the vector fields, the two actual frequency vectors agree, as
do the two ideal ones. The averaged state derivatives differ by
$O(\eps^2)$ by the single-arc comparison, the bound on $X$ and
\eqref{eq:round}. They act on an ideal difference of size $O(b)$,
and the term with $\Delta X$ obeys the preceding bound.
Gronwall therefore gives $\|Q\|_\infty\le C(B+\eps^2 b)$.

Let $\ell$ extract the receiving marked position, and use subscripts
$1,2$ for the two arcs and their stops. Set
\[
 v_*=\int_0^1 \mathcal Z'_1(\tau_2+t\Delta\tau)\,dt ,
 \qquad
 \widehat v_*=\int_0^1
   \widehat{\mathcal Z}'_1(\widehat\tau_2+t\Delta\widehat\tau)\,dt .
\]
Both normal components $\ell v_*,\ell\widehat v_*$ are uniformly
positive. For the same step the stops lie in a common crossing
window. For deep returns the nominal stops converge uniformly
to the same marked period by \eqref{eq:profile}, so both segments
remain in a common window of positive normal speed for large
$D,J$. By the single-arc estimates and the ideal acceleration
bound, $|v_*-\widehat v_*|\le C\eps^2$.
The crossing and output equations are
\[
 \Delta\tau=-\frac{\ell\Delta \mathcal Z(\tau_2)}{\ell v_*},\qquad
 \mathcal Z_1(\tau_1)-\mathcal Z_2(\tau_2)=\Delta \mathcal Z(\tau_2)+v_*\Delta\tau
\]
and likewise for the ideal arcs. In particular
$|\Delta\tau|\le C(b+B)$, which gives the mean estimate by the
positive lower duration bound. Since
$\|\Delta\widehat{\mathcal Z}'\|_\infty\le C b$ by smooth dependence,
\[
 |\Delta \mathcal Z(\tau_2)-\Delta\widehat{\mathcal Z}(\widehat\tau_2)|
 \le \|Q\|_\infty+C b|\tau_2-\widehat\tau_2|
 \le C(B+\eps^2 b).
\]
Subtracting the two crossing equations, and then the two stopped
outputs and projecting, gives
\[
 |\Delta\tau-\Delta\widehat\tau|
      +|\Delta Y_s-\Delta\widehat Y_s|\le C(B+\eps^2 b).
\]
The ideal stopped outputs use a common smooth map. For deep returns
this is the local return near the marked period by uniqueness of the
crossing in that window. Integrating its derivative along the input
segment proves the stated last inequality by \eqref{eq:profile} and
the uniform second derivative bound.

Finally, at any common tested frequency, variation of constants at
equal times costs $C\rho_i\|\Delta c_s\|_\infty$ in matrix norm, and
the stop change costs $C\rho_i|\Delta\tau|$. The inverse estimate
follows from the difference identity for inverses and the uniform
propagator bounds.
\end{proof}

For two successive return inputs on one half of a single trial,
the passive term satisfies
\[
 B\le C a^{-j}\Sigma_1+C\sum_{l\ge j}R_l^2=o(\delta_j)
\]
by \eqref{eq:trialbox}. Thus Lemma~\ref{lem:difference} applies
on the deep part of a half with this error even before imposing
any passive equations.

\section{A finite matching problem for arbitrary counts}\label{sec:matching}

\subsection{A uniform linear inverse}

On each edge use the nominal derivatives $A_s$ from
\eqref{eq:localresidual}, including the derivative across the change of
chart on the flight. At a shared middle retain two copies of the
internal pair in the linear problem. For an unknown active correction
$w_s$ prescribe
\begin{equation}\label{eq:linear}
 w_{s+1}-A_s w_s=\psi_s
\end{equation}
at each step and prescribe the difference of the two internal
corrections at each join. Prescribe one scalar at each global end,
the component of the internal correction perpendicular to the
initial unstable line or the final stable line, respectively.
At each end of a switch prescribe the component of the external
correction perpendicular to a given line close to $\R e$ of
Section~\ref{sec:generic}. This nominal line is forward unstable at
the source and forward stable at the target. All components
perpendicular to a line are taken against a unit normal.

\begin{lemma}\label{lem:inverse}
There are $n_{\rm inv}$, $\chi_0>0$ and $C$ with the following property.
Take any nonempty finite prefix of edges, with all half lengths
at least $n_{\rm inv}$ and all external lines within angle $\chi_0$ of their
nominal lines. The linear problem has a unique solution satisfying,
separately for $\lambda=\alpha$ and $\lambda=0$,
\[
 \max_s |w_s|_{s,\lambda}\le C\,\|\text{data}\|_\lambda .
\]
The data norm is the maximum of $|\psi_s|_{s+1,\lambda}$, the lengths of
the join differences, the absolute internal end components and
the absolute external end components multiplied by $\ee^{\lambda d_s}$
at their respective ends. The last incoming half may end at any
depth at least $n_{\rm inv}$, with the same final conditions at that node.
\end{lemma}

The constants of this lemma may depend on the chosen frequency array
and on $K$. The arc estimates used to choose $K$ are independent of
this inverse bound.

\begin{proof}
We give the argument of \cite[Section 3.3]{Xu} for these two norms.
On $M$ edges with $S$ switches the recurrences leave $2M+2S$ initial
scalars free, since both charts of a switch have dimension four.
The joins give $2(M-1)$ equations, the global ends two and the switches
$2S$. Thus it suffices to prove the estimate.

If there were no such constants, we could take minimum half length
tending to infinity, maximum angular error tending to zero and
corrections of norm one with data tending to zero. We pass to one
fixed $\lambda$. At a maximizing node take a local limit of the
weighted coordinates, multiplying the external pairs by
$\ee^{\lambda d_s}$ and leaving the internal pairs unchanged.
This uses diagonal extraction on windows of each fixed number of
steps about the node. There are only finitely many nominal types.
We may assume the distances to cuts and to middles either stay
fixed or tend to infinity, counting global ends as middles.
The limit has norm one at the chosen node.

At bounded distance from a cut, undo the external weights at every
fixed index. The resulting limit is still bounded, is nonzero at the
chosen node and solves the full variational recurrence along the
connection, including its flight. To see why this is impossible, on
the forward tail write that recurrence in eigenvector coordinates as
$z_{r+1}=(D+E_r)z_r$ with stable and unstable blocks satisfying
$\|D_s\|,\|D_u^{-1}\|\le q<1$ in a maximum norm. Start sufficiently
late that $\sup_{r\ge0}\|E_r\|<1-q$. This is possible by smoothness
and \eqref{eq:profile}. A bounded solution with zero stable component
at $r=0$ satisfies
\[
 z^s_r=\sum_{k=0}^{r-1} D_s^{r-1-k}(E_kz_k)^s,\qquad
 z^u_r=-\sum_{k=r}^\infty D_u^{r-1-k}(E_kz_k)^u .
\]
The second formula follows by iterating back from a bounded terminal
value. Taking suprema gives $z=0$. Thus the space of bounded
variations has dimension at most that of the stable block. The
tangent space of the local stable manifold supplies this dimension
of bounded variations, by contraction on that manifold. The inverse
return gives the corresponding assertion on the backward tail.
Transport to a common section is invertible by the transverse
crossings. The two tangent spaces have complementary dimensions
and intersect trivially by transversality of the connection.

At distances tending to infinity from the cuts the conjugated
derivatives tend to block diagonal matrices on each half. Indeed
both cross derivatives vanish at the mark and are $O(\ee^{-\mu d_s})$
at the profile by smoothness. Conjugation multiplies the internal
to external block by $\ee^{\lambda d_{s+1}}$ and the reverse block
by $\ee^{-\lambda d_s}$. Both therefore vanish in the limit for
either $\lambda$. The external diagonal block acquires a factor
$\ee^{-\lambda}$ on an outgoing half and $\ee^\lambda$ on an
incoming half. These factors preserve hyperbolicity and both lines
by the multiplier bounds of Section~\ref{sec:geometry}. Far from
the middles as well, the limit would be a bounded two-sided orbit
of a constant hyperbolic matrix, hence zero.

At bounded distance from a shared middle the two internal limits
agree at the join. Their period derivatives coincide, also at a
change of time units. They give a bounded two-sided orbit and
vanish. At the first end the internal limit belongs to the unstable
line and is bounded forward, and at the last end it belongs to the
stable line and is bounded backward. Each is zero. Every external
half-line has one of these same two conditions, since its weighted
projection datum and angular error tend to zero. These cases exhaust
the possible locations of a maximizing node, proving the estimate.
\end{proof}

\subsection{Return matrices and continuous boundary lines}

Fix $N\ge1$ and any allowed counts. Use all the arcs of a trial in
\eqref{eq:trialbox}. On a return of a passive band at mark $m$ let
$T_{i,s}$ be the actual transfer, $T_{i,s}^0$ the nominal transfer
at the same step of the connection and $U_{i,m}$ the nominal period
matrix at the mark. All three are in forward time. The matrix
$U_{i,m}$ is common to both sides of the mark when both are present.
A change of generation rescales the passive frequency and the period
by reciprocal factors. Suppress the indices on the right and set
\begin{equation}\label{eq:matchW}
 W_{i,s}=
 \begin{cases}
  T(T^0)^{-1}U &\text{on an incoming half},\\
  U(T^0)^{-1}T &\text{on an outgoing half}.
 \end{cases}
\end{equation}
These formulas use a single rule when returns are indexed from
the cut toward the middle. In that direction multiply the actual
transfer by the inverse nominal transfer on the right, then by the
limiting period matrix on the right. On an outgoing half this
gives $T^{-1}T^0 U^{-1}$. Inverting to recover forward time gives
the second expression in \eqref{eq:matchW}. Inversion preserves the
trace of a determinant-one matrix.

All $W_{i,s}$ have determinant one and
$\|W_{i,s}-U_{i,m}\|\le C_K\eps$ by \eqref{eq:returncompare} and
boundedness of the nominal transfers and their inverses. There are
only finitely many limiting matrices up to the choices already fixed.
By Section~\ref{sec:generic}, for $J$ large each $W_{i,s}$ stays on
the same side of both trace thresholds $\pm2$ as $U_{i,m}$,
uniformly on the whole trial set. On the elliptic neighborhoods set
\[
 \theta_{i,m}(W)=\arccos\big(\op{tr}(W)/2\big)\in(0,\pi),
 \qquad g_{i,m}(W)=1,\qquad
 \theta_{i,m}^0=\theta_{i,m}(U_{i,m}).
\]
Writing $\rot(t)$ for counterclockwise rotation through $t$, the
matrix of $W$ is $\rot(\theta)$ in the basis
$v,(W-\cos\theta\,I)v/\sin\theta$ for any fixed $v\ne0$, by the
characteristic equation. On the hyperbolic neighborhoods put
\[
 g_{i,m}(W)=\tfrac12\left(|\op{tr}(W)|
                      +\sqrt{\op{tr}(W)^2-4}\right).
\]
This is the absolute expanding multiplier. All these functions have
uniformly bounded derivatives on smaller closed neighborhoods
containing the trials.

Orient each band toward its switch. A step uses its actual transfer
in this direction, namely the inverse transfer for backward travel.
Its positive divisor is $g_{i,m}(W_{i,s})$ in either direction for
a return, and one for a flight. For a prefix ending at $r$ let
$P_r^{\rm tr}$ be its ordered transfer and $D_r$ the product of its
divisors. Put $Q_r=P_r^{\rm tr}/D_r$, writing $D,Q$ for the full
band. The empty product has $D=1$, $Q=I$. In particular $1\le D_r\le D$.

Take any fixed $0<b_0<1/2$, to be specified in
Section~\ref{sec:bands} before the final choice of $J$. For the
nominal unit vector $e$ at this switch end put
\begin{equation}\label{eq:clip}
 \zeta=\frac{Q^\mt e}{\max\{b_0^2,|Q^\mt e|^2\}},\qquad
 h=e+(I-ee^\mt)Q\zeta,\qquad
 h_\chi=e+\frac{\chi(h-e)}{\max\{\chi,|h-e|\}} .
\end{equation}
Here $0<\chi<\chi_0$ is fixed. We have $|\zeta|\le b_0^{-1}$,
$e^\mt h=e^\mt h_\chi=1$ and $|h_\chi-e|\le\chi$. Thus the angle
between $\R h_\chi$ and $\R e$ is at most $\arctan\chi$, as needed
for Lemma~\ref{lem:inverse}. On an empty band $h_\chi=h=e$.
These formulas are continuous for arbitrary $Q$ and Lipschitz on
bounded sets for fixed $\chi,b_0$. If $|Q^\mt e|\ge b_0$ then
$e^\mt Q\zeta=1$, so $Q\zeta=h$.

\subsection{The finite fixed point}

Apply Lemma~\ref{lem:inverse} with $\lambda=\alpha$ and $\psi_s=r_s$
from \eqref{eq:localresidual}. Choose the join data to make
$a_s^0+w_s$ agree internally across every shared middle. Prescribe
zero perpendicular components of the internal \emph{corrections}
at the two global ends. At a switch end choose the external datum
to put the \emph{full} external pair of $a_s^0+w_s$ on $\R h_\chi$,
using the continuous normal $\rot(\pi/2)h_\chi/|h_\chi|$.
The join data have size at most $C\ee^{-\mu n_m}$ by
\eqref{eq:profile}. The weighted external data have size at most
$C\ee^{-(\mu-\alpha)n_m}$, since they cancel the projected nominal
external pair. These bounds are $o(\eps^2)$ since $n_m\ge J^2$.
The recurrence data are $O(\eps^2)$ in receiving norms. Hence
$\max_s |w_s|_{s,\alpha}\le C\eps^2$, so the new active entries
$z'_{s,\rm act}=a_s^0+w_s$ satisfy their tube constraints for
large $J$. At every external endpoint for label $i=(l,d)$ we have
\begin{equation}\label{eq:endpoint}
 Z_*=\lambda_* h_\chi,\qquad \lambda_*=e^\mt Z_*,\qquad
 |Z_*|\le C\ee^{-\alpha n_m}
     \le C\ee^{-\alpha H_l/A_*}=o(1)R_l .
\end{equation}
Here we used \eqref{eq:reserve} and $r_*<\alpha/A_*$. Keep
$Z_*$ at the switch, including its copy on the passive side.

For every other node of the band use the provisional value
\begin{equation}\label{eq:fill}
 \widehat Z_r=\lambda_*(D_r/D)Q_r\zeta .
\end{equation}
This is the actual transport of $\lambda_*\zeta/D$ from the outer
node. At the inner endpoint its continuation would give
$\lambda_* Q\zeta$. In the far part of the same passive interval
extend the provisional values outwards from the outer node by the
ordinary transfers, using inverses as necessary. If the band is
empty start this extension directly at $Z_*$. Consequently all
passive steps except possibly the one adjacent to $Z_*$ obey the
ordinary transfer equation for these provisional values. This
description also covers an interval consisting of the endpoint alone.

On each passive interval of each label take the maximum $B$ of
$|\widehat Z_r|$ over all its nodes except the switch endpoint,
including both band and far portions, with empty maximum zero.
For all those nodes simultaneously set
\[
 Z'_r=\frac{R_l}{\max\{R_l,B\}}\widehat Z_r .
\]
The two passive intervals of the same label use separate factors.
Shared copies of a node carry the same pair, since they are assigned
at the same chronological position in the same interval, or are
both assigned the endpoint value. The active joins were imposed in
the linear problem. Thus all identifications hold and the passive
bounds follow from this formula and \eqref{eq:endpoint}.
By linearity the common factor preserves every transfer equation
away from the endpoint.

In particular, if $l<j$ on an edge of generation $j$, the label
was removed no later than edge $4l+2$, while the current edge has index
at least $4l+4$. Neither node of any of its steps is the removal
endpoint. Hence the new entries obey $Z'_{s+1}=T_{i,s} Z'_s$ on all
such steps. Integrating the oscillator equation on the trial arc
from $|Z'_s|\le R_l$ gives
$|Z'_{s+1}-Z'_s|\le C_{\rm slow}\rho_i R_l$ by the choice in
Section~\ref{sec:local}. This proves the last trial constraint.

We have a continuous self-map of \eqref{eq:trialbox}. Indeed the
arcs and all finite products vary continuously, the linear system
has a continuous inverse for the selected normals, and all
denominators in the two radial factors are positive. No bound on
a long product is required here. Brouwer's theorem gives a fixed
point, called a \emph{capped solution}, for every allowed schedule
and every $N\ge1$. At such a point $w_s=z_{s,\rm act}-a_s^0$,
and \eqref{eq:linear} with \eqref{eq:localresidual} yields
\[
 Y_s=a_{s+1}^0+w_{s+1}=z_{s+1,\rm act}.
\]
Thus the stored active recurrence is exact on every step. The only
possible passive discrepancies are on steps adjacent to the
corresponding external endpoints. We leave the omitted velocities
to be matched once those discrepancies have been removed.

\section{Variation during a long stay}\label{sec:stationary}
Fix a half of an edge in generation $j$ at mark $m$. Number its
nodes $s=0,\ldots,n$ in chronological order, where $n=n_m$.
Thus $d_s=s$ on an incoming half and $d_s=n-s$ on an outgoing
half. By \eqref{eq:clockest}, $H_j\le n\le C H_j$, including the
case $j(m)=j+1$. Write $\Delta X_s=X_{s+1}-X_s$ and set
\[
 h_s=\min(d_s,d_{s+1}),\qquad
 V_s=\max\{\delta_j,|\Delta z_{s,\mathrm{act}}|\}
 \qquad(0\le s<n).
\]
The norm here is unweighted. In particular $V_s$ bounds the
increment of the internal pair.

\begin{lemma}\label{lem:variation}
There are constants $C,D_*$ such that for all sufficiently large
$J$, every capped solution and every integer $D\ge D_*$ satisfy
\begin{equation}\label{eq:variation}
 \sum_{s<n} V_s\le C,\qquad
 \sum_{\substack{s<n\\h_s\ge D}}V_s
 \le C\big(H_j\delta_j+\eps+\ee^{-\alpha D}\big).
\end{equation}
In particular the second sum tends to zero uniformly, taking
first the upper limit as $J\to\infty$ and then $D\to\infty$.
In the middle of either half,
\begin{equation}\label{eq:central}
 V_s\le C\delta_j\qquad\text{if}\qquad n/4\le d_s\le 3n/4 .
\end{equation}
The bounds in \eqref{eq:variation} hold also for the variation
of the actual step means $\mbar_s$ and, with constant $C_K$, of
the matrices $W_{i,s}$ for every passive label in its band.
For these sequences we count a difference only when both
returns belong to the indicated set. The means have bounded
total variation per generation.
\end{lemma}

\begin{proof}
Write $u_s$ for the internal pair and $y_s$ for the external
pair, setting $y_s=0$ on a planar edge. By \eqref{eq:profile}
and \eqref{eq:trialbox},
\[
 |u_s-M_m^0|\le \eps+C\ee^{-\mu d_s},\qquad
 |y_s|\le C\ee^{-\alpha d_s}.
\]
Put $v_s=\Delta u_s$. It follows that
$V_s\le |v_s|+C\ee^{-\alpha h_s}+\delta_j$.
For two consecutive inputs the passive term of
Lemma~\ref{lem:difference} satisfies
\[
 B_s=\sum_{i\ \mathrm{passive}} R_l|\Delta z_{i,s}|
 \le C a^{-j}\sum_{l<j}a^l R_l^2+C\sum_{l\ge j}R_l^2
 =o(\delta_j).
\]
Indeed the first sum uses the slow increment constraint and
\eqref{eq:round}, the second uses just the radii, and both
estimates follow from \eqref{eq:tail}. This argument applies
even next to a switch endpoint.

Let $A$ be the internal derivative at the marked orbit for the
ideal frequencies. For any $0<\theta\le1$ we can take $D_*$ and
then $J$ sufficiently large that, whenever $h_s,h_{s+1}\ge D_*$,
\[
 f_s=v_{s+1}-A v_s,\qquad
 |f_s|\le\theta |v_s|+C\big(\ee^{-\alpha h_s}+\delta_j\big).
\]
Indeed the two returns have the same section and both inputs
approach the mark uniformly as $D_*,J$ grow. Their stored active
outputs are exact, so the internal difference of these outputs
is $v_{s+1}$. Apply \eqref{eq:localdifference} with the marked
derivative, taking the input at $s+1$ first and the input at $s$
second. Its internal component on the input difference is
$A v_s$ by the block splitting at the mark. The error is at most
$\theta|\Delta z_{s,\mathrm{act}}|+C B_s$ once
$C(\eps+\ee^{-\mu D_*})\le\theta$, giving the claim.

For $D\ge D_*$ the indices $h_s\ge D$ form an integer interval
$[b,t]$ if nonempty. Both $|v_b|$ and $|v_t|$ are bounded by
$C(\eps+\ee^{-\mu D})$. For the stable and unstable projections
$P^-,P^+$ of $A$ we have
$\|A^k P^-\|+\|A^{-k}P^+\|\le C q^k$ for $k\ge0$ and a common
$0<q<1$. Propagating the stable component from $b$ and the
unstable one from $t$ yields
\[
 |v_s|\le C_1\left(q^{s-b}|v_b|+q^{t-s}|v_t|
              +\sum_{r=b}^{t-1} q^{|s-r|}|f_r|\right).
\]
Here the stable sum uses $A^{s-1-r}P^-$ for $r<s$ and the
backward sum uses $-A^{s-1-r}P^+$ for $r\ge s$. The factor $q^{-1}$
is absorbed into $C_1$. This also covers a single index.

Choose $0<\lambda\le\alpha$ with $q\ee^\lambda<1$ and put
\[
 G_s=\delta_j+(\eps+\ee^{-\alpha D})
      \big(\ee^{-\lambda(s-b)}+\ee^{-\lambda(t-s)}\big).
\]
We have $h_s=D+s-b$ or $h_s=D+t-s$, so
$\ee^{-\alpha h_s}\le G_s$. Also
$G_r/G_s\le\ee^{\lambda|r-s|}$. Divide by $G_s$ in the preceding
estimate for $v_s$. The endpoint terms are bounded, and the
terms involving $\ee^{-\alpha h_r}+\delta_j$ are bounded by a
convergent geometric sum. The coefficient of
$\max_{b\le r\le t}(|v_r|/G_r)$ is at most
\[
 C_1\theta\sum_{k\in\Z}(q\ee^\lambda)^{|k|}.
\]
Choose $\theta$ to make this at most $1/2$ before fixing $D_*$
and the threshold on $J$. Thus $|v_s|\le C G_s$ and $V_s\le C G_s$.
Summing the two geometric series proves the second estimate
in \eqref{eq:variation}. It is automatic for an empty interval.
Adding at most $D_*$ bounded increments to the estimate at
$D=D_*$ and using \eqref{eq:clockest} proves the first.

Keep $D=D_*$. In the range of \eqref{eq:central} the distances
from $s$ to both ends of $[b,t]$ are at least $n/4-D_*-1$.
By $n\ge H_j$ and \eqref{eq:tail},
$\ee^{-\lambda n/4}=o(\delta_j)$ uniformly. This proves
\eqref{eq:central}, also with either cutoff shifted by any fixed
number of returns.

Finally, for adjacent returns with $h_s,h_{s+1}\ge D_*$,
Lemma~\ref{lem:difference} gives
$|\Delta\mbar_s|\le C V_s$ and
$\|\Delta T_{i,s}\|\le C_K V_s$ in the band.
The nominal return transfers differ from $U_{i,m}$ by
$O_K(\ee^{-\mu h_s})$ by \eqref{eq:profile} and smooth dependence
on the initial data and the stopping time. Their inverses obey
the same estimate relative to $U_{i,m}^{-1}$. The factors in
\eqref{eq:matchW} are uniformly bounded in the band. Taking a
difference of the product in either order gives
\[
 \|\Delta W_{i,s}\|
 \le C_K\big(V_s+\ee^{-\mu h_s}\big).
\]
The exponential has sum $O(\ee^{-\mu D})$ on $h_s\ge D$.
The remaining shallow differences at $D=D_*$ are bounded and
finite in number uniformly. This proves both variation estimates.
There are only four edges per generation, with bounded means
also on the flights. Thus including the jumps at the cuts and
middles adds a bounded amount to the variation of the means.
\end{proof}

\section{Passive propagation at a capped solution}
\subsection{The two far regions}\label{sec:far}

\begin{lemma}\label{lem:far}
Choose $K$ sufficiently large using the compact frequency box and
the clock constants. After the choice of periodic factors, for all
sufficiently large $J$ the following holds at every capped solution.
On any subinterval of either far region of a label of generation $l$,
the transfer and its inverse have Euclidean operator norm at most
$C_K\ee^{\xi H_l}$. The interval may start and end inside steps.
\end{lemma}

\begin{proof}
Form the product of the oscillator transfers on the actual arcs,
identifying the physical pair $(x,v)$ by the identity at each seam.
The estimates are for this linear product, with arbitrary starting
vector. Write $\rho=\rho_i$ in the time unit of generation $j$.
In particular $\rho\asymp a^{l-j}$ by \eqref{eq:round}.

\paragraph{Far past.}
Here $j<l-K$. On one arc use
\[
 D=c^{-1/2}v^2+c^{1/2}x^2,\qquad
 B=\frac{c'}{2c^{3/2}},\qquad
 \wt D=D+\rho^{-1}B x v .
\]
Since $(xv)'=\rho(v^2-cx^2)$ and $D'=-B(v^2-cx^2)$, we have
$\wt D'=\rho^{-1}B'xv$. The bounds on $c,c',c''$ in
Section~\ref{sec:local} and $c\ge\beta$ give
$\wt D\asymp |Z|^2$ for $\rho$ sufficiently large, as ensured
by the choice of $K$. Thus $|(\log\wt D)'|\le C/\rho$ for a
nonzero solution. Across a seam within an edge the change in
$\log\wt D$ is bounded by $C(|[c]|+\rho^{-1})$, by comparing
the two quadratic forms on the unit circle. The jump estimate
\eqref{eq:localjump} applies since the stored active recurrence is
exact. Return to Euclidean norm at the two ends of every edge
portion, paying a bounded cost even on a partial edge.

There are four edges and at most $C H_j$ steps per generation.
An upper bound for the logarithm of the norm in either direction is
\[
 C(l+1)+C\sum_{j<l-K}H_j a^{j-l}
       +C_K\sum_{j<l-K}H_j\delta_j .
\]
After division by $H_l$, the first term is $O(J^{-2})$ since
$(l+1)b_*^{-l}$ is bounded. By monotonicity of $H_j$ the second
is at most $C a^{-K}$ and the third is at most
$C_K\sum_j\delta_j=O_K(\eps)$.

\paragraph{Far future.}
Here $j>l+K$ and $K$ ensures $\rho\le1$. On a complete step $s$
of duration $\tau$ let $\mbar_s=\tau^{-1}\int_0^\tau c(t)\,dt$.
We claim
\begin{equation}\label{eq:average}
 \big\|T_{i,s}-\exp\big(\rho\tau\osc(\mbar_s)\big)\big\|
       \le C\rho^2 .
\end{equation}
Indeed the integral equation gives $\|T(t)-I\|\le C\rho t$
throughout the bounded step. Substituting this back gives
$I+\rho\int_0^\tau\osc(c(t))\,dt+O(\rho^2)$.
The integral is $\tau\osc(\mbar_s)$ by affinity, and the
exponential has the same expansion. The inverse satisfies the
estimate with a negative exponent by the reverse equation.
The constant is uniform on the original compact box.

The exponential is an isometry for
$|Z|_{\mbar_s}^2=\mbar_s x^2+v^2$. Thus the true step has norm at
most $1+C\rho^2$ in this norm. Changing to the next norm costs
at most $|\Delta\mbar|/(2\beta)$ in logarithm by differentiation
with respect to the mean. By Lemma~\ref{lem:variation} and its
consequences in Section~\ref{sec:stationary} the means have total
variation at most $C_K$ on a generation. This includes the bounded
number of changes between halves, flights and edges. A partial
step costs at most $C\rho$ in logarithm by direct integration.
Including the end comparisons with Euclidean norm gives the bound
$C_K+C\rho^2H_j$ on any portion of this generation. Direct
integration throughout gives $C\rho H_j$. Hence either direction
costs at most
\[
 C_K\min\{1,\rho H_j\}+C\rho^2 H_j
\]
in logarithm. In particular the constant on the quadratic term
uses only the original bounds on arcs, frequencies and step counts.

Write $\rho_j=\omega_i/(Ra^j)$ for the frequency in each time unit.
By \eqref{eq:clockest} and monotonicity of $w_j$,
\[
 \frac1{H_l}\sum_{j>l+K}\rho_j^2 H_j
 \le C\sum_{j>l+K}a^{l-j}\frac{w_j}{w_l}\le C a^{-K}.
\]
Fix $1/p<\vartheta<1$. From $\min\{1,x\}\le x^\vartheta$
and $\rho_j H_j\le C J^2 a^l w_j$ we get
\begin{equation}\label{eq:farsum}
 \frac1{H_l}\sum_{j>l+K}\min\{1,\rho_j H_j\}
 \le C J^{-2(1-\vartheta)}
       \frac{a^{-(1-\vartheta)l}}{w_l}
       \sum_{j\ge0}w_j^\vartheta=o(1).
\end{equation}
Indeed the quotient involving $l$ is bounded and $p\vartheta>1$.
All these sums dominate the corresponding partial sums, uniformly
also for small $l$. Choose $K$ so the bounds $C a^{-K}$ in the two
regions are less than $\xi/2$, then absorb the remaining costs
by increasing $J$ after the periodic factors have been fixed.
\end{proof}

\subsection{Products inside a band}\label{sec:bands}
Use chronological products, with the earliest factor on the right.
Reverse travel on a subinterval with transfer $P$ and divisor $D$
uses $\op{adj}(P/D)=P^{-1}/D$, since $\det P=1$. In dimension two
adjugation is linear, reverses products and preserves Euclidean
operator norm, as is seen by conjugating the transpose by a quarter
turn. Thus the following bounds apply in both orientations.

\paragraph{A uniform product estimate.}
Fix one half at a mark $m$ and a passive band label $i$. Abbreviate
$U=U_{i,m}$, $T_s=T_{i,s}$, $T_s^0=T_{i,s}^0$, $W_s=W_{i,s}$.
We have
\begin{equation}\label{eq:bandcompare}
 \|W_s-U\|\le C_K\eps,\qquad
 \|T_s-W_s\|\le C_K\ee^{-\mu d_s}.
\end{equation}
The first bound follows from \eqref{eq:returncompare} and
\eqref{eq:matchW}. For the second,
$\|T_s^0-U\|\le C_K\ee^{-\mu d_s}$ by \eqref{eq:profile}, the
duration estimate and smooth dependence of the bounded-frequency
oscillator transfer. Use either multiplication order in
\eqref{eq:matchW} and the bounded one-step matrices and inverses.
The error in replacing $T_s$ by $W_s$ thus has a summable bound
in the depth.

We give the product argument in physical coordinates. At an elliptic
mark put $\theta(W)=\theta_{i,m}(W)$ and define
\[
 \mathcal J(W)=\frac{W-\cos\theta(W)\,I}{\sin\theta(W)},\qquad
 F_W(t)=\cos t\,I+\sin t\,\mathcal J(W),\quad t\in\R .
\]
Cayley--Hamilton gives $\mathcal J(W)^2=-I$,
$F_W(t)F_W(u)=F_W(t+u)$ and $F_W(\theta(W))=W$.
The positive angle $\arccos(\op{tr}(W)/2)$ is unchanged by
inversion, while $\mathcal J(W^{-1})=-\mathcal J(W)$.
Thus reverse travel acts with angle $-\theta(W)$ in the same
coordinates. All sums below use the positive angles in forward time.

At a hyperbolic mark let $\sigma$ be the fixed sign of the expanding
root and $g(W)=g_{i,m}(W)$ its modulus. Define
\[
 \Pi(W)=\frac{\sigma W-g(W)^{-1}I}{g(W)-g(W)^{-1}},
 \qquad F_W(t)=\Pi(W)+t(I-\Pi(W)),\quad 0\le t\le1 .
\]
Here $\Pi(W)$ projects onto the expanding line along the contracting
line. We have $F_W(t)F_W(u)=F_W(tu)$ and
$F_W(g(W)^{-2})=\sigma W/g(W)$.
On the chosen neighborhoods $g(W)^{-2}\le q<1$ in this case.
In both cases $F_W(t)$ is bounded and Lipschitz in $W$ with
constants independent of $t$ in the indicated domain. This follows
from the fixed spectral margins and the formulas above.

Let $N_s=T_s$, $t_s=\theta(W_s)$ in the elliptic case and
$N_s=\sigma T_s/g(W_s)$, $t_s=g(W_s)^{-2}$ in the hyperbolic
case. Denote the respective operations of addition and
multiplication by $\star$. For a block $[h,k]$ of returns set
\[
 X_{h-1}=I,\qquad X_s=F_{W_s}(t_s\star\cdots\star t_h).
\]
For $s>h$ keep $u=t_{s-1}\star\cdots\star t_h$ fixed.
The composition rule gives
\[
 N_s X_{s-1}-X_s =
 [N_s-F_{W_s}(t_s)] X_{s-1}
 +F_{W_s}(t_s)[F_{W_{s-1}}(u)-F_{W_s}(u)] .
\]
By \eqref{eq:bandcompare},
\[
 \|N_s X_{s-1}-X_s\|
   \le C_K\big(\ee^{-\mu d_s}+\|W_s-W_{s-1}\|\big),
\]
omitting the difference at $s=h$.

Recall $h_s=\min(d_s,d_{s+1})$. For an integer depth $D$
let $B_D$ be the maximum norm of signed products of the $N_s$ over
all subblocks of $h_s\ge D$ on this half, including the identity.
Define
\[
 E_D=\ee^{-\mu D}+
 \sum_{\substack{s,s+1\ {\rm on\ this\ half}\\h_s,h_{s+1}\ge D}}
       \|W_{s+1}-W_s\|.
\]
By \eqref{eq:variation} and the resulting variation estimate for $W$,
$\lim_{D\to\infty}\limsup_{J\to\infty}\sup E_D=0$, where the
supremum includes all halves, labels in their bands, cutoffs,
allowed counts and capped solutions. Telescoping the defects above
with the remaining true products gives, on every such subblock,
\[
 \|N_k\cdots N_h-X_k\|\le C_K B_D E_D .
\]
The sum of the depth errors is geometric. Consequently
$B_D\le C_K+C_K B_D E_D$. Choose $D$ large once and then $J$
large to absorb the last term. This argument bounds a finite
maximum separately on each half with a common constant.
The at most $D$ remaining returns next to the cut have bounded
one-step norms. Each band has only a bounded number of halves
and flights for fixed $K$. Dropping the signs, we conclude that
\emph{every normalized band subproduct has norm at most $C_K$},
independently of the waits. With this bound fixed, the preceding
comparison on deeper subblocks has error at most $C_K E_D$.

\paragraph{The limiting matrices.}
We first describe the fixed factors supplied by the nominal
connection, following \cite[Section 3.2]{Xu}. Write $P_D^0$ for
the chronological product on the
$D$ returns nearest its cut, using $T_s^0$ and the signed
normalization above with $W_s=U$. Thus $h_s$ runs from zero to
$D-1$ in increasing order on entry and in decreasing order on
exit. The signed limiting return is $S=U$ at an elliptic mark and
$S=\sigma U/g(U)$ at a hyperbolic one. Its nonnegative powers
are bounded by the formulas for $F_U$. On any block with $h_s\ge D$
the signed nominal product of length $b$ equals
$S^b+O_K(\ee^{-\mu D})$, uniformly in $b$. Indeed, expanding
in the errors from $S$ bounds the sum of all terms with at least
one error by
\[
 C_K\left(\prod_{r\ge D}(1+C_K\ee^{-\mu r})-1\right)
       \le C_K'\ee^{-\mu D}.
\]
In particular the $P_D^0$ are bounded for all $D$.

In the elliptic case let the subscripts indicate the half and set
\[
 B_{\rm in}=\lim_{D\to\infty}U^{-D}P_D^0,\qquad
 B_{\rm out}=\lim_{D\to\infty}P_D^0U^{-D}.
\]
Adjoining $b$ further returns changes each expression by
$O_K(\ee^{-\mu D})$, using the block estimate and bounded
inverse powers. Both limits have determinant one.
In the hyperbolic case put $\Pi=\Pi(U)$ and define
\[
 L_{\rm in}=\lim_{D\to\infty}\Pi P_D^0,\qquad
 L_{\rm out}=\lim_{D\to\infty}P_D^0\Pi .
\]
The same Cauchy argument uses $\Pi S^b=S^b\Pi=\Pi$.
Here $S^b=\Pi+g(U)^{-2b}(I-\Pi)$, so the unprojected $P_n^0$
tend to these limits as well. Indeed set $n=D+b$ and let $b$
grow before increasing $D$. Each projected limit has rank one.
Apply the same proof with the first $D$ returns nearest the cut
omitted. By the block estimate the resulting incoming limit
differs from $\Pi$ by $O_K(\ee^{-\mu D})$,
hence is nonzero for large $D$. The same estimate holds for
the product from the middle down to depth $D$ on exit.
Attaching the invertible $P_D^0$ on the cut side preserves
nonvanishing. The incoming image at the middle is the expanding
line, and the outgoing kernel there is the contracting line.

Now take the actual signed products on the whole halves. For each
fixed $D$ the $D$ factors next to the cut converge uniformly to
their nominal ones by \eqref{eq:returncompare} and
\eqref{eq:bandcompare}. On the remaining block the product differs
from $F_U(t_k\star\cdots\star t_h)$ by at most $C_K(E_D+\eps)$,
using the estimate for $X_k$ and replacing $W_k$ by $U$.
On a hyperbolic half the argument of $F_U$ is at most
$q^{n_m-D}$, tending uniformly to zero. The signed product
therefore equals $L_{\rm in}+o(1)$ or $L_{\rm out}+o(1)$.
On an elliptic half the angle sum nearest the cut is
$D\theta_{i,m}^0+o(1)$ for fixed $D$. Factor the full rotation
off at the middle, which leaves $U^{-D}$ next to the retained
nominal block up to $o(1)$. This gives the chronological products
\begin{equation}\label{eq:ellhalf}
 \begin{aligned}
 & F_U\Big(\sum_{\rm in}\theta_{i,m}(W_{i,s})\Big)B_{\rm in}+o(1),
       &&\text{from cut to middle},\\
 & B_{\rm out}F_U\Big(\sum_{\rm out}\theta_{i,m}(W_{i,s})\Big)+o(1),
       &&\text{from middle to cut}.
 \end{aligned}
\end{equation}
In both cases the uniform error follows by taking the upper limit
in $J$ at fixed $D$ and then increasing $D$. Central flights
converge to their fixed invertible nominal transfers separately.

\paragraph{The lines at the cuts.}
The kernel of $L_{\rm in}$ is the forward decaying line of the
infinite nominal tail at the cut. To see this, consider the
unnormalized recurrence sufficiently far along the tail in
hyperbolic coordinates, starting the indices there at zero.
Write $z_{r+1}=(\op{diag}(D_s,D_u)+\mathcal E_r)z_r$ with
$\|D_s\|,\|D_u^{-1}\|\le q_0<1$ and $\sup_r\|\mathcal E_r\|$ small.
Bounded solutions with initial stable coordinate $v$ satisfy
\begin{equation}\label{eq:dichotomy}
 \begin{aligned}
 z_r^s&=D_s^r v+\sum_{k<r}D_s^{r-1-k}(\mathcal E_kz_k)^s,\\
 z_r^u&=-\sum_{k\ge r}D_u^{r-1-k}(\mathcal E_kz_k)^u .
 \end{aligned}
\end{equation}
These identities follow by forward and backward iteration.
Conversely the right sides define a contraction on bounded
sequences, also in the norm $\sup_r\ee^{\lambda r}|z_r|$ for
small $\lambda>0$. Indeed choose $\lambda$ with
$q_0\ee^\lambda<1$. The operator norms of the two sums are
bounded by a constant times $\sup_r\|\mathcal E_r\|$ by geometric summation,
and the starting depth may be increased to make this bound small.
The resulting unique bounded solution decays exponentially.
After transport to the cut this gives a line. It is in the
kernel since the signed normalization has modulus $g(U)^{-n}$
after $n$ returns. Equality follows by dimension. The same proof
on a reversed outgoing tail identifies the kernel of
$\op{adj}(L_{\rm out})$, hence the image of $L_{\rm out}$,
as the backward decaying line at its cut. Bounded one-arc transfers
and the duration bounds give exponential decay in continuous time
as well. This argument for a single hyperbolic end applies already
before imposing the exclusions in Section~\ref{sec:generic}.

\paragraph{Finite tests for lower bounds.}
Replace each signed half in a chronological band by its limiting
matrix or the main term in \eqref{eq:ellhalf}, and each flight by
its nominal matrix. The whole signed product changes by $o(1)$
uniformly, since the number of factors is bounded in terms of $K$
and the factors are uniformly bounded. For each nominal hyperbolic
type fix a decomposition of its rank-one factor into a nonzero
column times a nonzero row. A gap between consecutive rank-one
factors contributes the contraction
of the earlier column against the later row through the intervening
matrices. If the two halves share a hyperbolic mark this scalar is
nonzero because the expanding image and contracting kernel are
complementary. If just a flight intervenes, a zero contraction
would give a nonzero solution decaying at both ends of the
connection, excluded in Section~\ref{sec:generic}.

In any other gap the elliptic halves group into whole marks.
Indeed the spectral type is the same on both sides of a shared
mark and the band consists of entire edges. The nominal $U_{i,m}$
is identical on the two halves, also at a change of time units.
Hence the two adjacent $F_U$ factors combine with angle
\[
 \Phi_{i,m}=\sum_{s\ {\rm on\ both\ halves\ of}\ m}
                 \theta_{i,m}(W_{i,s}).
\]
The sum uses all $2n_m$ returns, excluding flights, also in a
future band. For each nominal elliptic type fix a basis
$b,\mathcal J(U)b$ with $b\ne0$. In that basis at the last
intervening elliptic mark $m$, the absolute contraction
in this gap has the form
\begin{equation}\label{eq:test}
 |w^\mt\rot(\Phi_{i,m})v|.
\end{equation}
Here $\rot$ is the usual planar rotation, $w$ is fixed, and $v$
is obtained from a fixed nonzero vector by fixed invertible factors
and rotations at earlier marks in the gap. Both lengths have
uniform upper and positive lower bounds. Indeed the finite list
of nominal types bounds the norms and inverse norms of the fixed
factors, and only boundedly many occur. The dependence of $v$ on
the earlier angles is uniformly Lipschitz, by telescoping. In
physical coordinates the amplitude $|w||v|$ of a contraction
$\ell F_U(t)z$ is
$\big((\ell z)^2+(\ell\mathcal J(U)z)^2\big)^{1/2}$.
It is uniformly comparable to $\|\ell\||z|$ by the bounded
changes of basis and their inverses.

List the tests on the infinite itinerary. For an included label
the past band is complete and the cutoff can only delete a
chronological suffix of its future band. Every gap in a retained
band was therefore a gap in the original list, with both halves
of each intervening elliptic mark retained. At most $M_K=2(2K+1)$
tests end at a given last elliptic mark $m$. The label must be
passive on its outgoing edge with $|l-j(m)|\le K$, and a given
label contributes at most once there since its bands and the
interiors of consecutive gaps are disjoint. Over the finite list
of nominal elliptic angles and integers $d$ set
\[
 2\eta=\min_{\theta=\theta_{i,m}^0,\ 1\le d\le M_K}
                      |\sin(2d\theta)|>0 .
\]
Positivity follows from irrationality of $\theta/\pi$.
If the list is empty take $\eta=1/2$.

Let $Q$ be the full normalized product oriented towards the switch
as in Section~\ref{sec:matching}. For every nonempty band,
\begin{equation}\label{eq:perp}
 \|(I-ee^\mt)Q\|=o(1).
\end{equation}
Indeed the last half in that orientation is hyperbolic and the
model product has image contained in $\R e$. For reverse travel
use the adjugate of the chronological model, whose last factor
is then the adjugate of the first hyperbolic half, with image equal
to its chronological kernel. The expanding signs only multiply
the product by a sign. This reasoning includes a zero model product.

The variation, far transfer and product estimates up to this point
use the trial constraints and the exact active recurrences. They
hold uniformly for $0<b_0<1/2$. We can now fix $0<b_0<1/2$ such that uniformly for large $J$,
\begin{equation}\label{eq:floor}
 \frac{|w^\mt\rot(\Phi_{i,m})v|}{|w||v|}\ge\eta/2
 \ \text{on all tests of the band}
 \quad\Longrightarrow\quad |Q^\mt e|\ge 2 b_0 .
\end{equation}
Indeed, under these tests every contraction is bounded away from
zero, including the fixed ones. The outer invertible factors have
bounded inverses. The model product, a bounded number of such
scalars times an outer column and row, has norm bounded below by
a positive constant determined by the nominal list and $\eta$.
The bound holds for the adjugate as well. Use the $o(1)$ product
error and $\|Q\|\le|Q^\mt e|+\|(I-ee^\mt)Q\|$ to obtain the
implication with a fixed margin. On an empty band $Q=I$ and
the conclusion is immediate. Thus $b_0$ can be chosen before $J$
and independently of the counts and the capped solutions.

\paragraph{Removal of the radial caps.}
Fix this $b_0$ and take $J$ sufficiently large. No lower bound
on a test is needed for this step. By \eqref{eq:clip} and
\eqref{eq:perp} the perpendicular component $h-e$ has norm at most
$b_0^{-1}o(1)$ on every nonempty band and is zero on an empty one.
Thus $h_\chi=h$ everywhere. By \eqref{eq:fill}, $D_r/D\le1$,
$|\lambda_*|\le |Z_*|$ and the uniform subproduct bound, every
provisional band value has norm at most $C_K|Z_*|$. Starting at
the outer node, or directly at $Z_*$ for an empty band,
Lemma~\ref{lem:far} and \eqref{eq:endpoint} give throughout the
passive interval
\[
 |\widehat Z_r|\le C_K\ee^{\xi H_l}|Z_*|
       \le C_K\ee^{-(\alpha/A_*-\xi)H_l}=o(1)R_l ,
\]
since $\alpha/A_*=4r_*$, $\xi=r_*/4$ and $H_l\ge J^2$.
The common radial factor on each side is therefore one.

We call the resulting fixed point a \emph{clipped solution}.
For every schedule and cutoff such a solution exists. It satisfies
$Z_*=\lambda_*h$ at the switch and $Z_r=\widehat Z_r$ from
\eqref{eq:fill} at every other band node, with exact outward
propagation in the far part. The floor in \eqref{eq:clip} is
the only remaining modification. Whenever $|Q^\mt e|\ge b_0$,
the identity $Q\zeta=h$ makes the passive equation exact also
on the step adjacent to $Z_*$.

\section{Selecting the counts by comparison of finite problems}
\label{sec:causal}
Only differences of the accumulated angles enter the selection.
We compare arbitrary solutions of two finite problems. In particular
the comparison allows several fixed points for the same counts.

\begin{lemma}\label{lem:compare}
Fix the frequency array, lifts, nominal branches, vectors $e$, floor,
$J$ and $R$ as above. Let $i$ be the label of a test \eqref{eq:test}
whose last intermediate elliptic mark is $m$. Take any two clipped
solutions in which this test is retained, with counts agreeing
strictly before $m$. Write $d=n_m^{(2)}-n_m^{(1)}$. Uniformly over
the two cutoffs, all allowed later counts and the solutions,
\begin{equation}\label{eq:phase}
 \begin{aligned}
 \Phi_{i,m}^{(2)}-\Phi_{i,m}^{(1)}
   &=2d\theta_{i,m}^0+o(1),\\
 \Phi_{i,h}^{(2)}-\Phi_{i,h}^{(1)}
   &=o(1) &&\text{at every earlier elliptic mark $h$ in the gap}.
 \end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
We first align the two prefixes, then estimate the differences on the common list.\par\smallskip
Write $k=j(m)$ and $b=4(k+1)$. Both halves at $m$ belong to the
test, so $0<m<4N$ for each cutoff $N$. Thus each table contains
all edges $0,\ldots,b-1$. Use a common list of those edges with
counts
\[
 \bar n_h=\min\{n_h^{(1)},n_h^{(2)}\}\quad(0\le h<b),
 \qquad \bar n_b=\lfloor H_{k+1}/2\rfloor .
\]
On the last incoming half take only the first $\bar n_b$ returns
from its cut in each table. This gives an artificial final node on
the planar edge $b-1$. In both original tables this node and the
next node lie in the central third of that half, even for $N=k+1$,
since $H_{k+1}\le n_b\le H_{k+1}+M_K$.

For $h<b$, consider either half present at $h$, writing $n=\bar n_h$
and $q=n_h^{(u)}-n$ for table $u=1,2$. Index the common returns by
$r=0,\ldots,n-1$ from the cut. The return with index $r$ goes from
depth $r$ to $r+1$ on the incoming half and from $r+1$ to $r$ on
the outgoing half. Pair it with the actual return of index
\[
 r\longmapsto
 \begin{cases}
 r,&r<\lfloor n/2\rfloor,\\
 r+q,&r\ge\lfloor n/2\rfloor .
 \end{cases}
\]
The omitted indices in this table are precisely
$\lfloor n/2\rfloor,\ldots,\lfloor n/2\rfloor+q-1$.
Match each flight to the flight of the same edge. Embed a common
source node into each table as the source of the matched step.
To reach the next matched source, follow the matched step by any
intervening skipped returns. This places the skips at the end of
the step in both orientations. Indeed, with $h_0=\lfloor n/2\rfloor$
the last matched index before the skipped block is $h_0-1$ on
the incoming half and $h_0+q$ on the outgoing half. On the latter
the indices are traversed in decreasing order. Cuts and actual middles before $b$
match exactly, including the two incident copies of each middle.
A common step with shifted cut index has all source depths at least
$n/3$. All skipped returns and both their endpoints are in the
central third for large $J$, since $q\le M_K$ and $n\ge J^2$.

Skips can occur only at $m\le h<b$, at most four marks, with at most
$8M_K$ skipped returns per table. Their edge generation $j$ satisfies
$k-1\le j\le k$, allowing the incoming half at a change of time unit.
In particular $\delta_j\le a\delta_k$. The aligned list has all
half lengths tending uniformly to infinity, as required for
Lemma~\ref{lem:inverse}.

\par\smallskip\noindent\textit{A common norm.}\enspace
Use $\Delta$ for the first value minus the second at matched nodes
or on matched steps. Read stored entries in their physical coordinates
and take active and passive slots according to the incident edge.
The active labels of all retained edges occur in both tables.
Extend missing passive labels by zero up to the larger cutoff. Put
\[
 A=\max_s|\Delta z_{s,\rm act}|_{s,0},\qquad
 B=\max_{s,i\ {\rm passive}}\ee^{-2\xi H_l}|\Delta z_{i,s}|,\qquad
 \D=\max\{A,B\},
\]
where $l$ is the generation of $i$, and an empty maximum is zero.
At every matched source,
\[
 \sum_{i\ {\rm passive}} R_l|\Delta z_{i,s}|
 \le 2B\sum_{l\ge0}\ee^{-(r_*-2\xi)H_l}=o(1)B
\]
by \eqref{eq:tail}. Thus Lemma~\ref{lem:difference} bounds the
coefficient and duration differences by $C\D$. For a passive label
present on both sides, on a matched step in generation $j$ it gives
\begin{equation}\label{eq:prefix-transfer}
 \|\Delta T_{i,s}\|+\|\Delta(T_{i,s}^{-1})\|
 \le C a^{l-j}\D .
\end{equation}
For the active outputs $Y_s$ of the matched steps themselves,
\[
 |\Delta Y_s-A_s\Delta z_{s,\rm act}|\le o(1)\D ,
\]
where $A_s$ is the nominal derivative on the common list. Indeed at
equal depths we have the same reference step. In the shifted case
the two inputs and the common reference approach the same marked
point by \eqref{eq:trialbox} and \eqref{eq:profile}. The derivative
at that point can replace $A_s$ with error $o(1)$ in operator norm.
All these comparisons concern the arcs starting at the aligned
sources, before taking any skips.

Call a label old if $l+K+3\le k$, and recent otherwise. For the
old labels the last possible outer mark of the future band is
$4(l+K+1)\le4(k-2)<m$. Their active intervals and both bands,
whenever present, lie entirely before the first change of count.
Both cutoffs contain them in full, and even the chronological
indices of their band steps coincide. Missing labels are recent.
For any fixed $c>0$, \eqref{eq:tail} gives
\begin{equation}\label{eq:recent}
 \sum_{l+K+3>k}\ee^{-cH_l}=o(\delta_k).
\end{equation}
This also covers the small $k$ for which there are no old labels.

\par\smallskip\noindent\textit{Old bands and external boundary data.}\enspace
In an old band, \eqref{eq:prefix-transfer} bounds the difference of
each transfer and its inverse by $C_K\D$. The nominal factors in
\eqref{eq:matchW} agree, so the difference of the logarithms of the
divisors and the difference of the normalized step matrices in either
direction are $O_K(\D)$. The band contains at most $C_KH_l$ steps
by \eqref{eq:clockest}. Telescope a normalized subproduct, using the
uniform bounds from Section~\ref{sec:bands} on the two subproducts
beside each changed factor. Its difference is $O_K(H_l\D)$.
The same bound holds for the ratios $D_r/D$ of \eqref{eq:fill}
by summing the logarithms on the complementary segment and using
that the exponential is $1$-Lipschitz on $(-\infty,0]$. The fixed
positive floor in \eqref{eq:clip} and the uniform bound on $Q$ give
\begin{equation}\label{eq:linediff}
 |\Delta h|+|\Delta\zeta|\le C_K H_l\D .
\end{equation}
For an empty band the line is fixed.

At a switch take the perpendicular projection relative to the first
solution's external line. For an old label the projected difference
of the two endpoint pairs is bounded by
$|\lambda_*^{(2)}|\,|\Delta h|$, since $Z_*^{(u)}=\lambda_*^{(u)}h^{(u)}$.
By \eqref{eq:endpoint} and \eqref{eq:linediff} this costs at most
$C_K\ee^{-\alpha H_l/A_*}H_l\D=o(1)\D$.
For a recent label each endpoint itself has length
$O(\ee^{-\alpha H_l/A_*})=o(\delta_k)$ by \eqref{eq:recent}.
The latter bound works for two unrelated lines and for bands
truncated in different places.

\par\smallskip\noindent\textit{The active estimate.}\enspace
The exact active recurrence identifies each matched output with
the next actual entry. A skipped return changes the internal
coordinate by $O_K(\delta_k)$ by \eqref{eq:central}. Its external
coordinates, if present, have size $O(\ee^{-\alpha\bar n_h/3})$
by the trial bound and the profile estimate. This is $o(\delta_k)$
since $j(h)=k$. Summing over the skips at the end of a matched
step gives recurrence data for the aligned list bounded by
\[
 |\Delta z_{s+1,\rm act}-A_s\Delta z_{s,\rm act}|
 \le C_K\delta_k+o(1)\D .
\]
All internal join differences vanish. The initial perpendicular
datum vanishes as well, since $m>0$ gives the same initial count,
reference value and prescribed line.

At the artificial end let $u$ denote the internal pair and $u^+$
its value one actual return later in each table. Let $A_b^{\rm int}$
be the internal derivative at the marked point of $b$. There are
no external slots on this last edge. By \eqref{eq:central} each
$|u^+-u|\le C_K\delta_k$. Lemma~\ref{lem:difference} on these
additional returns uses only differences at their sources, already
included in $\D$. It gives
\[
 |\Delta u^+-A_b^{\rm int}\Delta u|\le o(1)\D,\qquad
 |(I-A_b^{\rm int})\Delta u|\le C_K\delta_k+o(1)\D .
\]
Hyperbolicity and the finite list of nominal types give a uniform
inverse for $I-A_b^{\rm int}$. Thus even the full terminal difference
has this last bound up to a constant. Applying Lemma~\ref{lem:inverse}
in the unweighted norm, with the first solution's external lines,
now gives
\begin{equation}\label{eq:Adiff}
 A\le C_K\delta_k+o(1)\D .
\end{equation}

\par\smallskip\noindent\textit{The passive estimate.}\enspace
For recent labels $|\Delta z_{i,s}|\le 2R_l=o(\delta_k)$. At an old
external endpoint $|\Delta\lambda_*|\le A$. The estimates for old
bands and \eqref{eq:fill} consequently give
\[
 |\Delta z_{i,s}|\le C_K(1+H_l\ee^{-\alpha H_l/A_*})\D\le C_K\D
\]
throughout the band, including its outer node. At the switch
endpoint itself use the active bound, which also covers empty bands.

To reach any aligned node farther out, start at the common outer
band node and travel outwards. The far steps are exact. In the
past this uses inverses and there are no skips. In the future
allow skips in either table, inserting an identity in the other
list opposite each skipped return. Write $U_t,V_t$ for the two
resulting step matrices in order of travel and $X_t,X'_t$ for the
corresponding passive pairs. For any endpoint $r$ of this path,
\[
 X_r-X'_r=U_{r-1}\cdots U_0(X_0-X'_0)
   +\sum_{t=0}^{r-1}U_{r-1}\cdots U_{t+1}(U_t-V_t)X'_t .
\]
After dropping identities each remaining product is a genuine
subpath of the first solution, including all its own intervening
skips. Lemma~\ref{lem:far} bounds it by $C_K\ee^{\xi H_l}$.
The bound $|X'_t|\le R_l$ holds also at intermediate skipped nodes.
For matched steps \eqref{eq:prefix-transfer} and \eqref{eq:clockest}
give a total matrix difference at most
\[
 C\D\sum_{j\ge0}H_j a^{l-j}\le C J^2a^l\D .
\]
Every skipped return lies in the far future for this old label,
with $j\ge k-1>l+K$. Integration over one bounded step gives
$\|T-I\|\le C a^{l-j}\le C a^{1+l-k}$. There are at most $16M_K$
such terms across the two tables. Combining the bounds, for every
old passive pair on the prefix we have
\[
 |\Delta z_{i,s}|
 \le C_K\ee^{\xi H_l}
 \big[(1+J^2a^lR_l)\D+a^{l-k}R_l\big].
\]
Multiplication by $\ee^{-2\xi H_l}$ makes the coefficient of $\D$
uniformly $o(1)$ by \eqref{eq:tail}. The other term divided by
$\delta_k$ is bounded by
$C_K\ee^J a^l\ee^{-(r_*+\xi)H_l}=o(1)$.
Thus $B\le o(1)\D+o(\delta_k)$. Taking the maximum with
\eqref{eq:Adiff} and absorbing the $o(1)\D$ term proves
\begin{equation}\label{eq:prefix}
 \D\le C_K\delta_k .
\end{equation}

\par\smallskip\noindent\textit{Accumulated angles.}\enspace
For each intermediate elliptic mark $h\le m$ of the gap, the test
label occurs on both incident edges in both tables, within its
band. By \eqref{eq:prefix-transfer} and \eqref{eq:prefix} the
matched transfers differ by $O_K(\delta_k)$. At $h<m$ the nominal
return matrices in $W_{i,s}$ agree at each matched step. At $h=m$
different cut indices can occur only at depths at least
$\bar n_m/3$, where the two nominal matrices differ by
$O_K(\ee^{-\mu\bar n_m/3})$ by convergence to $U_{i,m}$.
Both orders of multiplication in \eqref{eq:matchW} have bounded
factors and inverses. Hence each matched angle difference is
$O_K(\delta_k+\ee^{-\mu\bar n_m/3})$ by smoothness on the fixed
elliptic branch. There are at most $C H_k$ matched returns per
mark. Their total error is $o(1)$ by \eqref{eq:clockest}.
At $m$ each additional return contributes
$\theta_{i,m}^0+O_K(\eps)$ by \eqref{eq:returncompare}.
Both halves are counted in forward time, also on a future band,
and use the same nominal angle even across a change of time unit.
The number of additional returns on each half is $|d|\le M_K$.
Taking the second sum minus the first proves
\eqref{eq:phase}.
\end{proof}

\begin{proposition}\label{prop:finite}
For all sufficiently large $J$ and every $R$ as above, there is one
infinite sequence of counts in the prescribed windows such that
for every $N\ge1$ clipped solutions exist and every such solution is
an exact trajectory of \eqref{eq:modal}. The uniform estimates on
arcs, durations and passive entries hold on all these trajectories.
\end{proposition}

\begin{proof}
Fix the counts strictly before $m$. For each test ending at $m$
in the untruncated list, exclude each integer in the window at $m$
for which some allowed continuation and some cutoff retaining
the test admit a clipped solution with
\[
 \frac{|w^\mt\rot(\Phi_{i,m})v|}{|w||v|}<\eta/2 .
\]
The same test can exclude at most one integer. Indeed suppose two
different integers have such witnesses, with difference $d>0$.
The two witnesses retain the same gap and use the same nominal
matrices, regardless of the portions outside it. In particular $w$
is fixed. By Lemma~\ref{lem:compare} and the Lipschitz dependence
on earlier rotations, the two unit vectors $v/|v|$ differ by $o(1)$.
Let $x$ be the oriented angle from $w$ to
$\rot(\Phi_{i,m}^{(1)})v^{(1)}$. The first normalized absolute value
is $|\cos x|$ and the second is
$|\cos(x+2d\theta_{i,m}^0)|+o(1)$. Since $1\le d\le M_K$,
\[
 2\eta\le|\sin(2d\theta_{i,m}^0)|
 \le |\cos x|+|\cos(x+2d\theta_{i,m}^0)|\le\eta+o(1),
\]
a contradiction for large $J$. The threshold is independent of
the prefix and the witnesses.

All finite tests occur in the untruncated list by
Section~\ref{sec:bands}. At most $M_K$ tests end at $m$, so among
$M_K+1$ integers choose the least one left. Recursion gives a
single infinite sequence. Each choice already protects every
retained test ending there under all later choices. This argument
requires no selection of a fixed point as a function of the counts.

Existence for each cutoff follows from Section~\ref{sec:matching}
and the removal of the radial caps in Section~\ref{sec:bands}.
Now \eqref{eq:floor} makes the floor in \eqref{eq:clip} inactive
on every band. Thus $Q\zeta=h$ and \eqref{eq:fill} agrees with
$Z_*$ at the switch, giving exact passive propagation everywhere.
All stored pairs agree across every join, including pairs that
change roles. The omitted position is zero and the omitted velocity
is the positive root determined by the same energy on both sides.
Returning to physical time on each arc gives a single autonomous
system with frequencies $\omega_i$ throughout. Uniqueness of its
flow joins the arcs into the asserted trajectory.
\end{proof}

\section{The infinite solution and its spectral regularity}\label{sec:limit}

\paragraph{A common time interval.}
Fix the choices of Proposition~\ref{prop:finite}, including the
infinite sequence of return counts. We use $s$ for physical time
in the equation with constant term $\beta$. Put $\lambda_j=Ra^j$.
For each truncation write $Y_i^{(N)}=(x_i^{(N)},v_i^{(N)})$ and
extend the array by zero on missing labels. Suppressing the superscript,
we have \eqref{eq:modal} in physical time,
\begin{equation}\label{eq:limit-system}
 \dot x_i=\omega_i v_i,\qquad \dot v_i=-\omega_i c x_i,\qquad
 c=\beta+S,\qquad S=\sum_i x_i^2,\qquad
 \sum_i v_i^2+\beta S+\tfrac12 S^2=E .
\end{equation}
Here $\beta=1/2000$ and $E=1001/2000$ are independent of $N$.
In particular $\beta\le c\le C$ and $\sum_i|Y_i|^2\le C$.
The same integer $\omega_i$ is used in every truncation containing $i$.

Let $\Delta_j^{(N)}$ be the duration of generation $j<N$ and
$T_N=\sum_{j<N}\Delta_j^{(N)}$. The four edges together have
between $H_j$ and $C H_j$ steps, each with duration in
$[d_{\min},d_{\max}]\subset(0,\infty)$ in the time unit
$\lambda_j^{-1}$. By
\eqref{eq:clock} and \eqref{eq:clockest},
\[
 \Delta_j^{(N)}\asymp \frac{H_j}{\lambda_j}
 \asymp \frac{J^2 L^p}{R}(L+j)^{-p}.
\]
Choose a subsequence along which every fixed duration converges
to $\Delta_j>0$. The summable upper bound gives
$T_N\to T_0=\sum_{j\ge0}\Delta_j\in(0,\infty)$.
With $s_j=\sum_{k<j}\Delta_k$, for every $s\in[s_j,s_{j+1}]$ we have
\begin{equation}\label{eq:limit-clock}
 \sum_{k>j}\Delta_k\le T_0-s\le\sum_{k\ge j}\Delta_k,\qquad
 T_0-s\asymp \frac{J^2 L^p}{R}(L+j)^{1-p}.
\end{equation}
The comparison follows by integrating the decreasing power.

\paragraph{Compact convergence and reconstruction.}
Extend each finite trajectory constantly after $T_N$ to a common
closed interval containing all the end times and $T_0$.
Each fixed pair has Lipschitz constant at most $C\omega_i$ there
by \eqref{eq:limit-system}. Arzelà--Ascoli and a further diagonal
extraction give uniform convergence of each pair to $Y_i=(x_i,v_i)$.
In particular
\begin{equation}\label{eq:limit-endpoint}
 Y_i^{(N)}(T_N)\longrightarrow Y_i^*:=Y_i(T_0),\qquad
 |Y_i^*|\le R_l\quad(i=(l,d)),
\end{equation}
since $l<N$ eventually and the terminal node bound applies.

On any $[0,b]$ with $b<T_0$, choose $j$ with $s_j>b$.
For all sufficiently large $N$ the finite generation $j$ starts
after $b$. Every label with $l>j$ is passive throughout $[0,b]$
and satisfies $|Y_i^{(N)}|\le C R_l$ there, including inside steps.
By \eqref{eq:tail} and \eqref{eq:round},
$\sum_{l,d}\omega_{l,d}^{2k}R_l^2<\infty$ for every integer $k\ge0$.
Consequently the convergence on $[0,b]$ is uniform in each norm
\[
 \|Y\|_{(k)}^2=\sum_i\omega_i^{2k}|Y_i|^2.
\]
This passes both the energy and the integral equations in
\eqref{eq:limit-system} to the limit on $[0,T_0)$.
Multiplication by $\omega_i$ maps the space of finite $(k+1)$-norm
boundedly to the space of finite $k$-norm. The function $S$ is
quadratic and continuous in the unweighted space. Thus the integral
equations give one continuous derivative in every norm, and induction
gives all time derivatives.

Define
\[
 w(s,x)=\sum_i\frac{x_i(s)}{\omega_i}e_{\omega_i}(x),\qquad
 w_s(s,x)=\sum_i v_i(s)e_{\omega_i}(x).
\]
All mixed derivatives converge locally uniformly in time and
uniformly up to both spatial endpoints. Indeed, for integers $m,h\ge0$
and any set of indices $I$,
\[
 \sum_{i\in I}\omega_i^m|\partial_s^h Y_i|
 \le \left(\sum_{i\in I}\omega_i^{-2}\right)^{1/2}
     \|\partial_s^hY\|_{(m+1)} .
\]
The first factor tends to zero on tails since the frequencies are
distinct positive integers. The series give real Dirichlet data and
$\|w_x\|_2^2=S$ by orthogonality of the normalized cosines.
In particular $w_{ss}+(\beta+\|w_x\|_2^2)Aw=0$.

\paragraph{Energy at high frequencies and at the terminal time.}
Let $I_j=\{j,j+1\}\times\{F,G\}$. On the open interval
$(s_j,s_{j+1})$ each fixed time lies in generation $j$ of every
sufficiently large truncation. Thus $|Y_i(s)|\le C R_l$ for
$i=(l,d)\notin I_j$ by the arc bound in Section~\ref{sec:local}.
Continuity gives the bound on the closed
interval, including each join from both sides.
The energy identity gives $E\le C_E\sum_i|Y_i|^2$.
We take $J$ large enough that the bound $2C^2\sum_l R_l^2$
for the contribution outside $I_j$ is less than $E/(2C_E)$.
It follows that throughout each closed generation
\begin{equation}\label{eq:limit-escape}
 \sum_{i\in I_j}|Y_i(s)|^2\ge c_{\rm a}>0,\qquad
 \sum_i\omega_i^{4\sigma}|Y_i(s)|^2\asymp\lambda_j^{4\sigma}
 \quad(\sigma>0).
\end{equation}
Indeed, $\omega_i\asymp\lambda_j$ on $I_j$, and the passive
contribution to the weighted sum is bounded uniformly in $j$ for
each fixed $\sigma$.

Write $Y_i^*=(x_i^*,v_i^*)$ and reconstruct $(w_*,z_*)$ by the
same two sine series from these coordinates. By
\eqref{eq:limit-endpoint} both profiles are smooth, with every even
spatial derivative vanishing at the endpoints.
Convergence against finitely supported modal tests and the uniform
energy bound give
$(w,w_s)\rightharpoonup(w_*,z_*)$ in $H^1_0\times L^2$ by density.
With $S_*=\sum_i(x_i^*)^2$ the energy of this pair is
\[
 E_*=\sum_i(v_i^*)^2+\beta S_*+\tfrac12 S_*^2
 \le 2(1+\beta)\sum_l R_l^2+2\left(\sum_l R_l^2\right)^2\le E/2
\]
for the same sufficiently large choice of $J$.

\paragraph{Upper and lower bounds on the spectral tail.}
For fixed construction parameters, \eqref{eq:clock} and
\eqref{eq:round} give constants $c_2,C_2>0$ with
\begin{equation}\label{eq:limit-weight}
 c_2 H_l\le \phi_p(\omega_i)\le C_2 H_l\quad(i=(l,d)).
\end{equation}
Indeed $\omega_i\asymp Ra^l$ and
$\log(\ee+\omega_i)\asymp L+l$.
For each $s<T_0$ all sufficiently high labels satisfy
$|Y_i(s)|\le C\exp(-r_*H_l)$, and this holds at $T_0$ by
\eqref{eq:limit-endpoint}. For any $0<r<r_*/C_2$, the weighted
tail is bounded by a constant times
$\sum_l\exp(-2(r_*-rC_2)H_l)<\infty$. The threshold for the
tail can depend on $s$.

To obtain a lower bound, keep a finite solution fixed and consider
the transfer of a single oscillator in its actual coefficient.
For every present label and every two times $s,s'\in[0,T_N]$,
\begin{equation}\label{eq:limit-bothways}
 |Y_i^{(N)}(s')|\le C_3\exp(C_3 H_l)|Y_i^{(N)}(s)| .
\end{equation}
Here $C_3$ is independent of $N,l,s,s'$. To see this, in the scaled
time of any step the oscillator satisfies
$x'=\rho v$, $v'=-\rho c x$, so
$(cx^2+v^2)'=c'x^2$. Positivity of $c$ and the uniform step bounds
on $c,c'$ and duration give a uniform bound in either direction
on every part of a step, independently of $\rho$.
The path between the two times meets at most two far portions,
one in $j<l-K$ and one in $j>l+K$. On each, Lemma~\ref{lem:far}
bounds the product of complete steps and its inverse by
$C_K\exp(\xi H_l)$. Partial endpoint steps cost a fixed factor.
For the remaining generations the total number of steps is at most
$C\sum_{|j-l|\le K}H_j\le C_K H_l$ by \eqref{eq:clockest}.
Multiplying the step bounds there proves \eqref{eq:limit-bothways}.
This argument applies to the coordinate of an active oscillator as
well, since it solves the linear equation with the coefficient
prescribed by the given trajectory.

The constant extension and coordinate convergence pass
\eqref{eq:limit-bothways} to every pair of times in $[0,T_0]$,
including the terminal coordinates. For each $j$, choose
$i_j=(l_j,d_j)\in I_j$ with $|Y_{i_j}(s_j)|^2\ge c_{\rm a}/4$ by
\eqref{eq:limit-escape}. Then for every $s\in[0,T_0]$,
\[
 |Y_{i_j}(s)|^2\ge \frac{c_{\rm a}}{4C_3^2}\exp(-2C_3H_{l_j}) .
\]
Since $l_j\in\{j,j+1\}$, these frequencies tend to infinity.
For $r>C_3/c_2$, \eqref{eq:limit-weight} shows that the weighted
summands fail to tend to zero. This proves a finite positive
$\phi_p$ radius at all the stated times.

This lower bound also tests the spectral gap condition in the
introduction. Given any sufficiently large integer $k$, choose
$j$ minimal with $cRa^j>k$, where $c>0$ is a common lower comparison
constant for $\omega_{i_j}/(Ra^j)$. Then
$k<\omega_{i_j}\le Ck$ and $H_{l_j}\le C'k$. After the fixed
rescaling below, the initial physical energy beyond $k$ is at
least $c'\exp(-C''k)$. This rules out the displayed tail condition
of \cite[Definition~2.2]{GGgap} in the full sine basis.

On any compact interval
before $T_0$, the derivative of $c$ in physical time is bounded.
The same oscillator energy identity on that whole interval shows
that $|Y_i(s)|$ and $|Y_i(0)|$ are comparable uniformly in $i$.
It follows that summability with any fixed nonnegative energy weight
is equivalent at any two preterminal times. In particular the entire
set of admissible radii is constant before $T_0$.

\paragraph{The classical string.}
Put $T=\sqrt\beta\,T_0$ and
$u(t,x)=\beta^{-1/2}w(t/\sqrt\beta,x)$.
At $s=t/\sqrt\beta$ we have $u_t=\beta^{-1}w_s$,
$u_{tt}=\beta^{-3/2}w_{ss}$ and $\|u_x\|_2^2=\beta^{-1}S$.
These identities give \eqref{eq:string} with data
$(u_0,u_1)=(u(0),u_t(0))$. The energy and trace satisfy
\[
 \HH(u,u_t)=\beta^{-2}E,\qquad
 (u_*,v_*)=(\beta^{-1/2}w_*,\beta^{-1}z_*),\qquad
 \HH(u_*,v_*)=\beta^{-2}E_* .
\]
In particular $\beta^{-2}E=2\,002\,000$ and
$\beta^{-2}E_*\le 1\,001\,000$. The fixed rescaling preserves weak
convergence. The positive gap
$\beta^{-2}(E-E_*)$ rules out every strongly converging subsequence
at $T$ by continuity of energy. At every occupied frequency,
\[
 E_{\omega_i}(u,u_t)=\beta^{-1}x_i^2+\beta^{-2}v_i^2 ,
\]
and the same formula holds for the trace. Thus the rescaling
preserves the spectral radii and gives \eqref{eq:radius}.
For fixed $\sigma>0$ and $s\in[s_j,s_{j+1}]$,
\eqref{eq:limit-escape} gives
$\log Z_\sigma(t)=4\sigma j\log a+O(1)$.
Since $T-t=\sqrt\beta\,(T_0-s)$, \eqref{eq:limit-clock} gives
\eqref{eq:lograte}. In particular the divergence holds along the
entire approach to $T$.

For uniqueness let $\wt u$ be another smooth solution with these
data, $d=u-\wt u$ and $c_f=1+\|f_x\|_2^2$. On a common compact
time interval the difference energy
$D=\|d_t\|_2^2+c_u\|d_x\|_2^2$ satisfies
\[
 D'=c_u'\|d_x\|_2^2
    +2(c_{\wt u}-c_u)\langle A\wt u,d_t\rangle\le C D .
\]
Indeed $|c_{\wt u}-c_u|\le(\|u_x\|_2+\|\wt u_x\|_2)\|d_x\|_2$.
Gronwall's inequality gives $d=0$. Any smooth continuation through
$T$ would give a strong energy trace there. Thus $T$ is the maximal
smooth lifespan, proving Theorem~\ref{thm:main}.

\paragraph{Spatial Gevrey regularity and the boundary.}
Here $s\ge1$ denotes a Gevrey order. For a real $L^2$ pair $(q,v)$,
summability of $\sum_n\exp(2r n^{1/s})E_n(q,v)$ for some $r>0$
is equivalent to each $f\in\{q,v\}$ having a smooth representative
on $[0,\pi]$ with
\begin{equation}\label{eq:limit-compatible}
 \|f^{(k)}\|_\infty\le C D^k(k!)^s,\qquad
 f^{(2k)}(0)=f^{(2k)}(\pi)=0\qquad(k\ge0)
\end{equation}
for some $C,D>0$. These are precisely the bounds for a smooth
odd $2\pi$-periodic Gevrey extension, since the even derivatives
are the matching conditions at both reflection points.
For a smooth solution of \eqref{eq:string} the boundary conditions
on these derivatives follow recursively from the boundary values and
$\partial_t^2\partial_x^{2k}u=c_u\partial_x^{2k+2}u$, and then by
time differentiation for $u_t$.

Indeed, from spectral summability, Cauchy--Schwarz bounds
$\sum_n n^k|f_n|$ by
\[
 \left(\sum_n\exp(2r n^{1/s})|f_n|^2\right)^{1/2}
 \left(\sum_n\exp(-r n^{1/s})\right)^{1/2}
 \sup_{y>0} y^k\exp(-r y^{1/s}/2).
\]
The supremum is one for $k=0$ and equals
$(2sk/(\ee r))^{sk}\le(2s/r)^{sk}(k!)^s$ for $k\ge1$.
Termwise differentiation gives \eqref{eq:limit-compatible}.
Conversely, integrate the sine coefficient by parts $k$ times.
The boundary terms vanish by the even derivative conditions and the
sine zeros. Thus $|f_n|\le C' D^k(k!)^s n^{-k}$.
Using $k!\le k^k$ for $k\ge1$ and taking
$k=\lfloor(n/(2D))^{1/s}\rfloor$ gives $|f_n|\le C'2^{-k}$, hence
$|f_n|\le 2C'\exp(-(\log 2)(n/(2D))^{1/s})$.
Any smaller positive exponent coefficient gives the required
summability, including the factor $n^2$ for $q$.
These estimates also identify summability at every $r>0$ with
\eqref{eq:limit-compatible} for every $D>0$, allowing $C$ to depend
on $D$. Since $n^{1/s}=o(\phi_p(n))$ for each $s>1$,
the latter conclusion holds for the same data, every state before
breakdown and the weak trace, simultaneously for all such $s$.

\section{Necessary growth for Gevrey data}
\label{sec:gevrey-necessary}

All solutions in this section are smooth solutions of
\eqref{eq:string}. We use physical time and the classical coefficient. Write
$q_n=\langle u,e_n\rangle$, $p_n=q_n'$, $\mathcal E_n=p_n^2+n^2q_n^2$,
$S=\|u_x\|_2^2$, $c=1+S$, and
\[
 E=\sum_{n\ge1}\mathcal E_n+\tfrac12 S^2,\quad
 M^2=\|Au\|_2^2+\|A^{1/2}u_t\|_2^2,\quad
 F(t)=\int_0^t M(\tau)^2\,d\tau,\quad I(h)=F(T-h).
\]
For a smooth solution, $E$ is constant, $1\le c\le C_*:=\sqrt{1+2E}$
and $M^2=\sum_n n^2\mathcal E_n$. All differentiations below take
place on compact subintervals of $[0,T)$.

The exponent below is consistent with the division into two
time regions for linear equations with a prescribed speed
\cite[Theorem~2.3 and Remark~2.9]{GGloss}. In that setting a
derivative bound of order $h^{-P}$, $P>1$, leads to the frequency
scale $n^{1-1/P}$ by balancing $nh$ and $h^{1-P}$. For Kirchhoff's
equation a first-order weighted energy inequality and a frequency
split appear in \cite[Proposition~3.3 and the proof of Theorem~2.1]{GGqa}
and \cite[(2.11)]{GGalmost}. We use a second-order estimate in
order to retain the integral of $M^2$ and explicit constants.

\begin{theorem}\label{thm:gevrey-necessary}
Suppose $0<T<\infty$, $M$ is unbounded on $[0,T)$, and for some
$s>1$ and $r>0$,
\[
 \sum_{n\ge1}\exp(2r n^\alpha)\mathcal E_n(0)<\infty,
 \qquad \alpha=1/s.
\]
Put $P=(1-\alpha)^{-1}$ and $k=2P-1$. Then
\begin{equation}\label{eq:necessary-I}
 \liminf_{h\downarrow0} h^k I(h)\ \ge B:=\left(\frac{k}{E}\right)^k(4r)^{k+1},
 \qquad
 \limsup_{h\downarrow0}h^P M(T-h)\ \ge\ \sqrt{kB}.
\end{equation}
In particular, a single such singular solution with data in every
Gevrey class $s>1$ must satisfy
$\limsup_{h\downarrow0}h^m M(T-h)=\infty$ for every $m>0$.
\end{theorem}

\begin{proof}
We have $E>0$ by unboundedness. Put
$K=\|A^{1/2}u_t\|_2^2$ and $V=\|Au\|_2^2$.
The equation gives
\[
 (c')^2\le 4(c-1)K,\qquad c''=2K-2cV .
\]
Fix a nonzero mode, suppress its index in $q,p$, and set
\[
 D=c^{-1/2}p^2+c^{1/2}n^2q^2,\qquad
 b=\frac{c'}{2c^{3/2}},\qquad
 L=\log D,\qquad x=\frac{qp}{D},\qquad
 \theta=\frac{p^2-cn^2q^2}{p^2+cn^2q^2}.
\]
The cancellation here is related to the modified energies of
Tarama \cite[\S3]{Tarama} and Ghisi and Gobbino
\cite[\S3.1, equations (3.3)--(3.7)]{GGenergy}.
In our notation the latter energy is $D+bqp$, whose derivative
is $b'qp$. We integrate the logarithmic derivative of $D$ itself.
This keeps the energy positive without a frequency restriction
involving $b$. Uniqueness for the linear modal equation gives $D>0$.
Since $D'=-b(qp)'$, we have
\[
 L'=-\frac{c'}{2c}\theta=-b(x'+xL'),\qquad
 |x|\le \frac1{2n},\qquad |\theta|\le1 .
\]
Integration by parts gives the identity
\[
 L(t)-L(0)=-[bx]_0^t+\int_0^t(b'-bL')x\,d\tau .
\]
In fact
\[
 b'-bL'=c^{-3/2}
 \left(K-cV-\frac{(3-\theta)(c')^2}{4c}\right).
\]
The term subtracted from $K-cV$ lies in $[0,cK]$, since
$4(c-1)\le c^2$. This bound also holds with $\theta$ replaced by zero,
which gives the formula for $b'$ alone. Consequently
\[
 |b'-bL'|,\ |b'|\le c^{-1/2}(K+V)\le M^2.
\]
Using $c^{-1/2}\mathcal E_n\le D\le c^{1/2}\mathcal E_n$ we obtain
\begin{equation}\label{eq:gevrey-mode}
 \mathcal E_n(t)\le C_*\mathcal E_n(0)
 \exp\!\left(\frac{|b(0)|+|b(t)|+F(t)}{2n}\right)
 \le C_*\mathcal E_n(0)
 \exp\!\left(\frac{|b(0)|+F(t)}{n}\right).
\end{equation}
This includes identically zero modes. In particular, using
$|\mathcal E_n'|\le(C_*-1)n\mathcal E_n$ after time $T-h$ yields
for every $0<h<T$ and $0\le t<T$
\begin{equation}\label{eq:gevrey-two-time}
 \mathcal E_n(t)\le C_*\mathcal E_n(0)
 \exp\!\left(\frac{|b(0)|+I(h)}{n}+(C_*-1)nh\right).
\end{equation}

To keep the sharper constant in \eqref{eq:gevrey-mode}, we first
bootstrap the endpoint term. Put $\nu=1/(1+\alpha)$.
Whenever the exponent in a bound of the form
$\mathcal E_n(t)\le C_*\mathcal E_n(0)\exp(Q(t)/n)$ has
$Q(t)\ge0$, splitting at $N=(Q(t)/d)^\nu$ for any $0<d<2r$ gives
\begin{equation}\label{eq:gevrey-split}
 M(t)^2\le E N^2+C_d,\qquad
 C_d=C_*\sum_{n\ge1} n^2\exp(d n^\alpha)\mathcal E_n(0)<\infty .
\end{equation}
Indeed, $n\ge N$ implies $Q(t)/n\le d n^\alpha$, and
$\sup_{n\ge1} n^2\exp(-(2r-d)n^\alpha)<\infty$.
With $Q=|b(0)|+F$, this proves $F(t)\to\infty$ as $t\uparrow T$
and $M(t)=O(F(t)^\nu)$. Now $|b(t)|\le M(t)$ and $\nu<1$, so
$Q=(|b(0)|+|b(t)|+F(t))/2=(1/2+o(1))F(t)$ in the first bound
of \eqref{eq:gevrey-mode}. Repeating \eqref{eq:gevrey-split} and
letting $d\uparrow2r$ yields
\[
 \limsup_{t\uparrow T}\frac{F'(t)}{F(t)^{1+1/k}}
 \le \frac{E}{(4r)^{1+1/k}},
 \qquad 2\nu=1+1/k.
\]
Integrate $-(F^{-1/k})'=F'/(kF^{1+1/k})$ from $T-h$ to $T$
to obtain the first assertion of \eqref{eq:necessary-I}.
If $\limsup h^P M(T-h)=L_*<\infty$, integration of
$M(T-h)^2\le(L_*+\varepsilon)^2 h^{-2P}$ for small $h$ gives
$\limsup h^k I(h)\le(L_*+\varepsilon)^2/k$.
This proves the second assertion. For the last assertion choose
$s>1$ sufficiently close to one that $P>m$.
\end{proof}

\paragraph{Consequences for earlier clocks.}
The clock of \cite[Theorem~1 and the following estimate]{Xu} gives
$M(T-h)\asymp h^{-1}\log^2(1/h)$ at $\sigma=1/2$.
Theorem~\ref{thm:gevrey-necessary} excludes every finite Gevrey
order $s>1$ for data producing that rate. This uses the proved
growth of the solution itself. A one-sided estimate on its Fourier
tail alone would not give the exclusion. The near-analytic clock
in \eqref{eq:lograte} passes this test for every $s>1$.

\begin{corollary}\label{cor:lognecessary}
Consider a smooth solution on $[0,T)$ with $0<T<\infty$.
Suppose the initial series is finite with weight $\exp(2r\phi_p(n))$,
where $r>0$. If $M$ is unbounded, then $p>1$, $I(h)\to\infty$ as
$h\downarrow0$, and
\[
 \liminf_{h\downarrow0} h\,(\log I(h))^{p-1}
     \ge \frac{2^{p+2}r}{E(p-1)},\qquad
 \limsup_{h\downarrow0} h^{1/(p-1)}\log M(T-h)
     \ge \left(\frac{8r}{E(p-1)}\right)^{1/(p-1)}.
\]
\end{corollary}

\begin{proof}
When $p<1$, the hypothesis implies the weight condition at $p=1$.
It suffices to work with $p\ge1$. The initial series is then finite
also with weight $\exp(2\sqrt n)$ because $\sqrt n=o(\phi_p(n))$.
The first split in the preceding proof applied at $s=2$ proves
$F\to\infty$ and $M=o(F)$. Thus for the sharper bound
\eqref{eq:gevrey-mode} we have $Q/F\to1/2$.

Fix $c>E/(2^{p+2}r)$ and choose $u$ and $d$ with
\[
 \frac{1}{2^{p+2}r}<u<\frac{c}{E},\qquad
 0<d<2r,\qquad du>2^{-p-1}.
\]
Set $N^2=uF(\log F)^p$ near $T$. Then
$\log(\ee+N)/\log F\to1/2$ and $dN\phi_p(N)/F\to 2^p du>1/2$.
The function $y\phi_p(y)$ is nondecreasing for
$2\log(\ee+y)\ge p$ by differentiation. Thus $n\ge N$ implies
$Q/n\le d\phi_p(n)$ for all sufficiently late times. As in
\eqref{eq:gevrey-split},
\[
 F'\le EN^2+C_*\sum_n n^2\exp(d\phi_p(n))\mathcal E_n(0)
       \le cF(\log F)^p
\]
eventually. The series is finite since $\log n=o(\phi_p(n))$.
For $p=1$ this gives $(\log\log F)'\le c$, contradicting
$F\to\infty$ in finite time. For $p>1$ integrate
$-((\log F)^{1-p})'\le(p-1)c$ to $T$ and take $c$ down to its
lower threshold. This gives the first limit inequality.

Take $a<T$ arbitrarily close to $T$ with $0<a$ and $T-a<1/2$.
For $t$ sufficiently close to $T$ we have $F(t)>\max(1,2F(a))$.
By the mean value theorem some $v\in(a,t)$ satisfies
$M(v)^2=(F(t)-F(a))/(t-a)>F(t)$. Hence
\[
 (T-v)^{1/(p-1)}\log M(v)
 \ge \tfrac12\big((T-t)(\log F(t))^{p-1}\big)^{1/(p-1)} .
\]
Letting $a$ approach $T$ and using the first inequality proves
the second.
\end{proof}

Taking $\sigma=1/2$ gives $Z_{1/2}=M^2$. The wave of
Theorem~\ref{thm:main} therefore attains the logarithmic order
of growth in Corollary~\ref{cor:lognecessary} for each $p>1$.
The constants of the construction need not be optimal.

\begin{corollary}\label{cor:dichotomy}
Among the spectral weights $\phi_p$ with $p\in\R$, finite-time
smooth breakdown as in Theorem~\ref{thm:main}, meaning conservation
of energy, absence of a strong trace and divergence of all
$Z_\sigma$ for $\sigma>0$, is possible at some positive initial
radius if and only if $p>1$. For weights $n^{1/s}$ with $s>0$ it
is possible if and only if $s>1$.
\end{corollary}

\begin{proof}
The positive directions follow from Theorem~\ref{thm:main} and
\eqref{eq:gev}. For $p\le1$ use Corollary~\ref{cor:lognecessary}.
For $0<s\le1$ the weight is at least $n=\phi_0(n)$, already
excluded.
\end{proof}

\section{A second construction and Lean verification}
\label{sec:formal}

\subsection{The power clock at order three}

There is a shorter route for a restricted range of orders. It
provides a separate check using the terminal offsets of \cite{Xu}.
For this paragraph only put
\begin{equation}\label{eq:three}
 \kappa=(\log a)/3,\qquad H_j=(J+j)^2+\lceil a^{j/3}\rceil,\qquad
 \delta_j=e^{-\kappa(J+j)},\qquad R_l=e^{-\alpha H_l/4}.
\end{equation}
The estimates using the original offsets require $H_j\delta_j$
small and the passive offset error bounded by a small multiple of
$\delta_j^2$. For the first requirement the new exponential term
costs at most $2e^{-\kappa J}$. For the second,
\[
 H_j a^{-j}\delta_j^{-2}
 \le e^{2\kappa J}\big((J+j)^2e^{-\kappa j}+2\big).
\]
Its supremum grows at most like $C(1+J^2)e^{2\kappa J}$.
In the offset estimate this quantity multiplies a moment of the
passive radii of order $O(e^{-cJ^2})$ for $c>0$. More precisely,
the low squared-sum error from a node of generation $j$ to the
last node is bounded by
\[
 C\sum_{k\ge j} H_k a^{-k}\sum_l a^lR_l^2
 \le C' H_j a^{-j}\sum_l a^lR_l^2 .
\]
The first inequality sums the slow increments times twice the
radius over the remaining steps. The second follows by
$H_{j+d}\le C(1+d)^2a^{d/3}H_j$. The omitted high terms cost
$C\sum_{l\ge j}R_l^2=o(\delta_j^2)$. The same ratio bound gives
a summably small far-future relative cost
$C\sum_{d>K}(1+d)^2a^{-2d/3}$ as $K$ increases. The adjacent ratio
is at most two for large $J$, since $a<18/5$ and $a^{1/3}<2$.
All constants depending on $K$ are absorbed after its choice.

Thus equality of the exponential rates in the two smallness
requirements is allowed. For comparison, multiplying the bare
requirements $H_j\delta_j\ll1$ twice and
$H_j a^{-j}\ll\delta_j^2$ once would require $H_j^3a^{-j}\ll1$.
The actual second requirement contains the small moment, which
is essential at equality. No fixed positive moment permits this
particular bound for $H_j\asymp a^{\gamma j}$ with $\gamma>1/3$.
This restriction concerns that estimate alone.

In this second construction the finite equations use baseline
$\beta-B$ and doubled energy $E+G+\beta B-B^2/2$, with $B,G$ the
squared terminal positions and velocities summed over $l<N$.
They are uniformly small. On the common extraction let
$b=\beta-B>0$ for the limiting offset. Then
$u(t)=b^{-1/2}w(t/\sqrt b)$ multiplies the two terms of $E_n$
by $b^{-1}$ and $b^{-2}$, respectively, so preserves every
radius. The lifespan is multiplied by $\sqrt b$. The conserved
doubled energy is $(E+G+\beta B-B^2/2)/b^2$ and the trace has
energy $(G+\beta B-B^2/2)/b^2$. Since $\omega_i\le U a^l$
for a fixed $U$, a radius $\alpha/(8U^{1/3})$ works for the
weight $n^{1/3}$ by \eqref{eq:three}. The remaining time in
generation $j$ is comparable, for fixed parameters, to $a^{-2j/3}$.
Thus this second solution has $Z_\sigma(t)\asymp (T-t)^{-6\sigma}$.
In particular its growth for $M$ realizes the power in
Theorem~\ref{thm:gevrey-necessary} for $s=3$.

\subsection{Statements checked in Lean}

The Lean development uses zero-based indices and physical frequency
$n+1$. The definition \texttt{GevreyData} requires \texttt{Summable}
for the displayed nonnegative series. All spectral norms in the
singularity statement have accompanying domain assertions. The
standalone formulation \texttt{SineString.result} imports only
Mathlib, specifies the derivatives and integrals on the string, and
compares the lifespan with every smooth solution of the same data.
The constants in the table are in the namespace \texttt{Kirchhoff}.

The proof imports the certified connections and the analytic
infrastructure of \cite{Xu} at the revision in the bibliography.
The coefficient $\beta$ and energy $E$ in the main construction
are fixed throughout. The Lean comparison of the actual one-step
maps uses estimates for stopped short arcs. The mean-transfer
proof can work with the first-order expansion used in
\eqref{eq:average}. The integer selection compares all witnesses
of failed tests. The limiting proofs keep the time intervals and
terminal coordinates on a common extraction.

A positive finite spectral radius is expressed by summability at
a positive radius and failure at every sufficiently large radius.
The weak trace uses the graph representation
$(u,A^{1/2}u,u_t)$ in three copies of $L^2$. For pairs of real
coordinates Lean also uses the maximum norm. Changing the norm
or the normalization of a projection row only changes intermediate
constants.

\begin{center}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.40\linewidth}>{\raggedright\arraybackslash}p{.55\linewidth}@{}}
\toprule
Lean theorem & Mathematical conclusion\\
\midrule
\texttt{gevrey\_classical} &
The explicit equation, one common pair of data, every $s>1$ and $r>0$,
maximality, uniqueness, energy and full divergence.\\[3pt]
\texttt{gevrey\_G2}, \texttt{gevrey\_G1} &
One datum for all orders, and the resulting separate existence
assertion.\\[3pt]
\texttt{gevrey\_log\_family} &
Theorem~\ref{thm:main} for every real $p>1$, with the trace,
energy bounds and rate for the same trajectory.\\[3pt]
\texttt{gevrey\_exact\_order} &
Corollary~\ref{cor:threshold} on the initial pair, the smooth strip
and the weak terminal profiles.\\[3pt]
\texttt{Necessary.two\_time}, \texttt{Necessary.growth} &
Estimate~\eqref{eq:gevrey-two-time} and both bounds
in~\eqref{eq:necessary-I}.\\[3pt]
\texttt{Necessary.log\_growth}, \texttt{Necessary.log\_bounded} &
The two bounds in Corollary~\ref{cor:lognecessary} and the
endpoint obstruction.\\[3pt]
\texttt{log\_breakdown\_iff}, \texttt{gevrey\_breakdown\_iff} &
The two equivalences in Corollary~\ref{cor:dichotomy}.\\[3pt]
\texttt{gevrey\_strengthened}, \texttt{gevrey\_three\_and\_above} &
The separate construction \eqref{eq:three} with a common radius
for $s\ge3$, a smooth weak trace, a gap and the power rate.\\
\bottomrule
\end{tabular}
\end{center}

The necessary estimates use eventual lower bounds for every smaller
constant to express lower limits and frequent strict lower bounds
to express upper limits. This permits infinite limits. The spatial
Gevrey characterization \eqref{eq:limit-compatible} and the
literature discussion are presented here as mathematical arguments.
The standalone comparison also uses \texttt{gevrey\_string},
\texttt{gevrey\_power\_clock} and \texttt{Necessary.two\_time\_sine}.
These give the joint conclusions and the modal bound in physical
variables, with the weak limit specified by all sine coordinates
and the uniform energy bound. The statements in the table are
proved without assuming an external
PDE existence or regularity theorem.

\section*{Attribution and verification}
This paper and its Lean development adapt Jianuo Xu's construction
and formalization \cite{Xu} under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
The new work includes the waiting times, variation estimates,
passive propagation, regularized matching, chronological selection,
spectral thresholds and necessary growth estimates. OpenAI Codex
was used extensively for the mathematics, writing, Lean proofs and
local verification. The accompanying project identifies the checked
statements and gives reproduction instructions. No human review of
the new proofs is claimed. This work is also licensed under CC BY 4.0.
When an arXiv version is listed below, theorem and equation
numbers in our citations refer to that version.

\end{document}